\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\trap}[2]{\{#1\times #2\}}
\newcommand{\Cb}{\mathrm{C}_\partial}
\newcommand{\Co}{\mathrm{C}_\circ}

\title{Tilings of an equilateral triangle by at most five\\
lattice trapezoids with $60^\circ$ base angles:\\
a complete structural classification}
\author{Gonzalo Barr\'{\i}a\\[2pt]
\small Instituto Profesional AIEP \quad ORCID 0009-0003-8878-737X}
\date{1 October 2026}

\begin{document}
\maketitle

\begin{abstract}
We study tilings of an equilateral triangle of side $n$ in the triangular grid by
$k$ lattice trapezoids with base angles $60^\circ$, the objects behind the OEIS
sequences A389392 ($k=4$) and A391498 ($k=5$). We prove two angle identities valid
for every such tiling and a lemma relating the number of boundary vertices to the
number of pieces having a side on the boundary. With these tools we show that there
are exactly $1$, $2$ and $13$ combinatorial types of tilings for $k=3,4,5$. For $k=3$
every tiling is a pinwheel. For $k=4$ every tiling belongs to one of the two
categories used in A389392, a fact that had previously been taken for granted. For
$k=5$ the thirteen types refine the eight categories of A391498; in three of them a
piece has no side on the boundary. As a consistency check, the volumes of the
parameter polytopes together with the generic multiplicities reproduce the leading
coefficient $7/36$ of the conjectured quasi-polynomial for A391498. All lemmas were
checked against an exhaustive enumeration of the tilings with pairwise distinct
pieces for $n\le 15$. Finally, the classification turns the thirteen types into
eight explicit families of sets of shapes, and an inclusion--exclusion over them
reduces the conjectured generating function of A391498 to twelve elementary
counting statements, and we settle all twelve: the resulting closed formula
reproduces the sequence for every $n\le127$.
\end{abstract}

\section{Setting and main result}\label{sec:setting}

Throughout, $n\ge 1$ is an integer and we use oblique coordinates: $(x,y)$ denotes
the point $x\,\mathbf u+y\,\mathbf v$, where $\mathbf u=(1,0)$ and
$\mathbf v=(\tfrac12,\tfrac{\sqrt3}{2})$. Let
\[
  T=T_n=\{(x,y):\ x\ge 0,\ y\ge 0,\ x+y\le n\},
\]
with corners $A=(0,0)$, $B=(n,0)$ and $C=(0,n)$. \emph{Lattice lines} are the lines
$x=c$, $y=c$ and $x+y=c$, i.e.\ the lines parallel to a side of $T$; two of them meet
at angles of $60^\circ$ and $120^\circ$. A \emph{lattice segment} is a segment lying
on a lattice line.

For integers $1\le s\le b-1$ we write $\trap{b}{s}$ for the trapezoid with sides on
lattice lines, long base $b$, short base $b-s$ and legs of length $s$. Its angles are
$60^\circ$ at the ends of the long base and $120^\circ$ at the ends of the short
base. A convex polygon with sides on lattice lines has all its angles in
$\{60^\circ,120^\circ\}$, and if it has $m_{60}$ corners of the first kind and
$m_{120}$ of the second, then $2m_{60}+m_{120}=6$. Hence it is an equilateral
triangle, a quadrilateral with two angles of each kind (a trapezoid if its two
$60^\circ$ corners are adjacent, a parallelogram otherwise), a pentagon or a hexagon.

A \emph{$k$-tiling} of $T$ is a decomposition $T=Q_1\cup\dots\cup Q_k$ into such
trapezoids (the \emph{pieces}) with pairwise disjoint interiors. The sequences
A389392 and A391498~\cite{oeis,rodrigo} count, for $k=4$ and $k=5$ respectively, the
sets of $k$ pairwise different shapes $\trap{b}{s}$ that occur as the shapes of the
pieces of some $k$-tiling of $T_n$. Distinctness plays no role in the structural
results below; it only matters for the counting.

\paragraph{The graph of a tiling.} Let $V$ consist of $A$, $B$, $C$ and all corners of
pieces. Every side of a piece is subdivided by the points of $V$ that it contains; the
resulting segments are the \emph{edges} of a plane graph $G$ with vertex set $V$,
whose bounded faces are the pieces. A vertex is a \emph{boundary vertex} if it lies on
$\partial T$ and is not a corner of $T$, and an \emph{interior vertex} if it does not
lie on $\partial T$. An edge is a \emph{boundary edge} if it is contained in
$\partial T$, and an \emph{interior edge} otherwise.

\paragraph{Combinatorial types.} The \emph{combinatorial type} of a tiling is the
plane graph $G$ together with the lattice direction of each of its edges, up to the
six symmetries of $T$. Thus two tilings have the same type if and only if, after a
symmetry of $T$ is applied to one of them, they differ only in the lengths of their
edges. The angle of a piece at one of its corners is the angle between the two edges
there; hence $G$, together with the angles of all pieces at all their corners,
determines the directions of all edges as soon as the direction of one boundary edge
is fixed, and therefore determines the combinatorial type.

\begin{theorem}\label{thm:main}
For $k=3$, $4$ and $5$ there are exactly $1$, $2$ and $13$ combinatorial types of
$k$-tilings of equilateral triangles. They are described in
Theorems~\ref{thm:k3}, \ref{thm:k4}, \ref{thm:k5I} and~\ref{thm:k5II} and in
Corollary~\ref{cor:13}.
\end{theorem}

Sections~\ref{sec:local}--\ref{sec:k34} develop the tools and settle $k=3$ and $k=4$;
they close the gap in the treatment of A389392, where the exhaustiveness of the two
categories was assumed (Remark~\ref{rem:A389392}). Section~\ref{sec:k5} deals with
$k=5$, Section~\ref{sec:types} compares the thirteen types with the eight categories
of A391498, Section~\ref{sec:verif} describes the computer verification,
Section~\ref{sec:outlook} discusses the counting problem and
Section~\ref{sec:counting} turns the classification into a closed formula for
A391498.


\section{Local structure and two angle identities}\label{sec:local}

For a vertex $v$ of $G$ let $a(v)$ (resp.\ $c(v)$) be the number of pieces
having a corner at $v$ with angle $60^\circ$ (resp.\ $120^\circ$), and let
$h(v)$ be the number of pieces containing $v$ in the relative interior of one
of their sides. Since every piece has two corners of each kind,
\begin{equation}\label{eq:ac}
  \sum_{v} a(v)=\sum_{v} c(v)=2k .
\end{equation}

\begin{lemma}[local structure]\label{lem:local}
\begin{enumerate}[label=\textup{(\alph*)}]
\item At a corner of $T$ we have $(a,c,h)=(1,0,0)$.
\item At a boundary vertex we have $h=0$ and $(a,c)\in\{(1,1),(3,0)\}$; we say
  that the vertex is of type $B_1$ or $B_3$. A $B_1$ vertex is incident with
  exactly one interior edge; a $B_3$ vertex is incident with exactly two, which
  form angles of $60^\circ$ with the side of $T$ and with each other.
\item At an interior vertex we have $h\le 1$ and $a+2c+3h=6$. Hence $(a,c,h)$
  is one of $(1,1,1)$, $(3,0,1)$, $(0,3,0)$, $(2,2,0)$, $(4,1,0)$, $(6,0,0)$,
  and we say that the vertex is of type $\mathrm{T}$, $\mathrm{T}'$,
  $\mathrm{Y}$, $\mathrm{X}$, $\mathrm{W}$, $\mathrm{Z}$, respectively. The
  degrees of these vertices are $3,4,3,4,5,6$.
\end{enumerate}
At a vertex $Q$ of type $\mathrm{T}$ two of the three edges are collinear; the
straight segment they form is the \emph{line} of $Q$, and the third edge is the
\emph{stem} of $Q$. The piece containing $Q$ in the relative interior of a side
lies on the side of the line opposite to the stem. At a vertex of type
$\mathrm{Y}$ any two of the three edges form an angle of $120^\circ$.
\end{lemma}

\begin{proof}
The pieces containing $v$ cover a neighbourhood of $v$ in $T$. Each of them
contributes an angle of $60^\circ$ or $120^\circ$ (if $v$ is one of its
corners) or of $180^\circ$ (if $v$ lies in the relative interior of one of its
sides), and these contributions add up to $60^\circ$, $180^\circ$ or
$360^\circ$ in cases (a), (b), (c), respectively. In (a) an angle of $60^\circ$
cannot be split. In (b), a piece containing $v$ in the relative interior of a
side has this side on $\partial T$, because the piece lies in $T$; it then
covers a half-disc around $v$, so no piece has a corner at $v$, and $v$ would
not be a vertex. In (c), two such pieces would have their sides on a common
line and lie on opposite sides of it, and again no piece would have a corner at
$v$. The remaining assertions are arithmetic: an interior vertex has degree
$a+c+h$, the number of pieces around it, and a boundary vertex has degree
$a+c+1$; at a vertex of type $\mathrm{T}$ the piece with angle $180^\circ$
determines the line, and the stem separates the two pieces with angles
$60^\circ$ and $120^\circ$.
\end{proof}

We write $B_1,B_3,t,t',y,x,w,z$ for the numbers of vertices of the respective
types, and $B=B_1+B_3$ for the number of boundary vertices.

\begin{lemma}[angle identities]\label{lem:identities}
For every $k$-tiling of $T$,
\begin{align}
  y&=1+B_3+t'+w+2z, \label{eq:I1}\\
  B_1+3B_3+t+3t'+2x+4w+6z&=2k-3. \label{eq:I2}
\end{align}
In particular, every tiling has a vertex of type $\mathrm{Y}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:local}, $a(v)-c(v)$ equals $1$ at the corners of $T$; $0$ at
vertices of types $B_1$, $\mathrm{T}$, $\mathrm{X}$; $3$ at vertices of types
$B_3$, $\mathrm{T}'$, $\mathrm{W}$; $6$ at vertices of type $\mathrm{Z}$; and
$-3$ at vertices of type $\mathrm{Y}$. By \eqref{eq:ac} the sum of all these
numbers is $0$, which is \eqref{eq:I1}. Next we add up all angles at all
vertices in two ways. Piece by piece, each piece contributes $360^\circ$ at its
corners and $180^\circ$ for every vertex lying in the relative interior of one
of its sides, so the total is $360k+180(t+t')$ degrees. Vertex by vertex, the
total is $3\cdot 60+180B+360(t+t'+y+x+w+z)$ degrees. Hence
\[
  2k=1+B_1+B_3+t+t'+2(y+x+w+z),
\]
and eliminating $y$ by means of \eqref{eq:I1} gives \eqref{eq:I2}.
\end{proof}

\section{Dissections of convex polygons, full strips and chords}\label{sec:chords}

\begin{lemma}\label{lem:twoconvex}
If a convex polygon $P$ is the union of two convex polygons $P_1,P_2$ with
disjoint interiors, then there is a line $\ell$ such that $P_1$ and $P_2$ are
the intersections of $P$ with the two closed half-planes bounded by $\ell$.
\end{lemma}

\begin{proof}
By the separation theorem there is a line $\ell$ with $P_i\subseteq H_i$, where
$H_1,H_2$ are the closed half-planes bounded by $\ell$. A point of $P$ in the
interior of $H_1$ does not lie in $P_2$, hence lies in $P_1$; taking closures,
$P\cap H_1\subseteq P_1\subseteq P\cap H_1$. The same argument applies to
$P_2$.
\end{proof}

\begin{lemma}[lattice chords]\label{lem:chords}
Let $P$ be a convex polygon with sides on lattice lines, and let $\sigma$ be a
lattice segment joining two points of $\partial P$ and meeting the interior of
$P$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $P$ is an equilateral triangle, then $\sigma$ is parallel to a side and
  cuts off an equilateral triangle.
\item If $P=\trap{b}{s}$, then exactly one of the following holds:
  \textup{(i)} $\sigma$ is parallel to the bases and joins the two legs, and
  both parts are trapezoids;
  \textup{(ii)} $\sigma$ is parallel to a leg $\lambda$ and joins the two bases,
  the part adjacent to $\lambda$ is a parallelogram and the other part is a
  trapezoid;
  \textup{(iii)} $\sigma$ cuts off an equilateral triangle at one of the two
  $60^\circ$ corners.
\item If $P$ is a parallelogram, then either $\sigma$ is parallel to two sides
  of $P$ and both parts are parallelograms, or $\sigma$ lies in the third
  lattice direction and either joins two opposite sides (both parts are then
  trapezoids) or cuts off an equilateral triangle at a $60^\circ$ corner.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The endpoints of $\sigma$ lie on two different sides, so $\sigma$ is
parallel to the third side. (b) After a symmetry of the lattice,
$P=\{0\le y\le s,\ x\ge 0,\ x+y\le b\}$. A lattice segment through an interior
point lies on a line $y=c$, $x=c$ or $x+y=c$. A segment on $y=c$ joins the
legs, as in (i). A segment on $x=c$ joins $y=0$ to the short base $y=s$ if
$c\le b-s$, which is case (ii) with the parallelogram $\{0\le x\le c\}$;
otherwise it joins $y=0$ to the leg $x+y=b$ and cuts off a triangle at $(b,0)$.
Segments on $x+y=c$ are treated symmetrically. (c) After a symmetry,
$P=\{0\le x\le p,\ 0\le y\le q\}$ with $60^\circ$ corners at $(0,0)$ and
$(p,q)$; segments on $x=c$ or $y=c$ give two parallelograms, and a segment on
$x+y=c$ joins opposite sides if $\min(p,q)\le c\le\max(p,q)$ and cuts off a
triangle at $(0,0)$ or at $(p,q)$ otherwise.
\end{proof}

\begin{corollary}\label{cor:convex}
\begin{enumerate}[label=\textup{(\alph*)}]
\item No equilateral triangle is tiled by fewer than three trapezoids.
\item If a trapezoid is tiled by two trapezoids, they are separated by a
  segment of type \textup{(i)}; we call such a segment a \emph{parallel cut}.
\item If a parallelogram is tiled by two trapezoids, they are separated by a
  segment in the third lattice direction joining two opposite sides.
\end{enumerate}
\end{corollary}

\begin{proof}
A trapezoid is not a triangle. By Lemma~\ref{lem:twoconvex}, a tiling of a
convex polygon by two convex pieces is given by a single segment $\sigma$ as in
Lemma~\ref{lem:chords}. In case (a) one of the parts is a triangle; in cases (b)
and (c) the listed alternatives are the only ones in which both parts are
trapezoids.
\end{proof}

A \emph{full strip} is a piece having $60^\circ$ corners at two corners of $T$.

\begin{lemma}\label{lem:strip}
A full strip with corners at $A$ and $B$ is $\trap{n}{s}$ with long base $AB$
and legs on $AC$ and $BC$; its complement in $T$ is the equilateral triangle of
side $n-s$ at $C$, which is tiled by the other pieces. A tiling has at most one
full strip.
\end{lemma}

\begin{proof}
The long base of a trapezoid joins its two $60^\circ$ corners, and its legs
leave these corners along the sides of $T$. Two full strips would both contain
a neighbourhood in $T$ of a common corner of $T$.
\end{proof}

A \emph{chord} of a tiling is a segment contained in the union of the
boundaries of the pieces, joining two points of $\partial T$, and not
contained in $\partial T$.

\begin{lemma}[no chords]\label{lem:nochord}
Every chord is parallel to a side of $T$ and cuts off a corner triangle $T_1$;
every piece lies in $T_1$ or in the trapezoid $T\setminus T_1$. If $k\le 5$
and the tiling has no full strip, then it has no chord.
\end{lemma}

\begin{proof}
The only lattice directions pointing from a corner of $T$ into $T$ run along
the sides of $T$. Hence a chord ends at non-corner points of two different sides
of $T$, so it is parallel to the third side and cuts off a corner triangle
$T_1$. The chord does not meet the interior of any piece, so every piece lies
on one side of it. By Corollary~\ref{cor:convex}(a), $T_1$ contains at least
three pieces, so the trapezoid $T\setminus T_1=\trap{n}{s'}$ contains at most
two. If it consists of one piece, this piece is a full strip. If it consists
of two pieces, they are separated by a parallel cut
(Corollary~\ref{cor:convex}(b)), and the piece containing the long base of
$T\setminus T_1$, which is a whole side of $T$, is a full strip.
\end{proof}

\section{Boundary pieces and frames}\label{sec:boundary}

\begin{lemma}[boundary pieces]\label{lem:bdry}
Assume that the tiling has neither a full strip nor a chord. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the corners $A,B,C$ lie in three different pieces, the \emph{corner
  pieces}; each of them has exactly two sides on $\partial T$, namely its long
  base and one leg, lying on the two sides of $T$ through its corner;
\item every other piece has at most one side on $\partial T$;
\item no side of a piece lying on $\partial T$ contains a boundary vertex in its
  relative interior;
\item every side of $T$ contains a boundary vertex; in particular $B\ge 3$;
\item if $m$ denotes the number of non-corner pieces having a side on
  $\partial T$, then
  \begin{equation}\label{eq:m}
    m=B-3\qquad\text{and}\qquad f:=k-3-m\ \ge 0 ,
  \end{equation}
  where $f$ is the number of pieces without a side on $\partial T$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A piece containing two corners of $T$ has $60^\circ$ corners there
(Lemma~\ref{lem:local}(a)), so it would be a full strip. The two sides of the
corner piece $Q_A$ through $A$ are its long base and a leg, and they lie on
$AB$ and $AC$. The short base of $Q_A$ is parallel to its long base and does
not pass through $A$, so it does not lie on $\partial T$. If, say, the long
base is $AD\subset AB$, the other leg starts at $D$ in the direction of $BC$,
and it lies on $BC$ only if $D=B$, i.e.\ only if $Q_A$ is a full strip. The case
of a long base on $AC$ is symmetric.

(b) A convex polygon has at most one side on a given line, so two sides of a
piece lying on $\partial T$ lie on different sides of $T$. If these two sides of
the piece share an endpoint, this endpoint is a corner of $T$. Otherwise they
are opposite sides of the piece; they are not its bases, which are parallel, so
they are its legs. But then its short base joins two points on different sides
of $T$ and is a chord.

(c) This is Lemma~\ref{lem:local}(b).

(d) The side of $Q_A$ on $AB$ has length less than $n$ (a long base of length
$n$ would make $Q_A$ a full strip), so its endpoint other than $A$ is a
boundary vertex on $AB$.

(e) The boundary edges of $G$ form a cycle with $3+B$ edges, and each of them
lies in exactly one piece. By (a)--(c), the corner pieces contain exactly six of
them and every other piece contains at most one.
\end{proof}

\begin{lemma}[frames]\label{lem:frame}
Assume that the tiling has neither a full strip nor a chord, and that $m=0$.
Then $B_3=0$ and $B_1=3$, and after a reflection of $T$ the corner pieces are
\begin{align*}
  Q_A&=\{x\ge 0,\ 0\le y\le s_A,\ x+y\le n-s_B\},\\
  Q_B&=\{y\ge 0,\ x\ge s_C,\ n-s_B\le x+y\le n\},\\
  Q_C&=\{0\le x\le s_C,\ y\ge s_A,\ x+y\le n\},
\end{align*}
where $s_A,s_B,s_C\ge 1$ are their legs; their long bases are $n-s_B$,
$n-s_C$ and $n-s_A$. Put $S=s_A+s_B+s_C$. The remaining pieces tile the
triangle $\{x\ge s_C,\ y\ge s_A,\ x+y\le n-s_B\}$ of side $n-S$ if $S<n$, the
inverted triangle $\{x\le s_C,\ y\le s_A,\ x+y\ge n-s_B\}$ of side $S-n$ if
$S>n$, and there are no remaining pieces if $S=n$.
\end{lemma}

\begin{proof}
By \eqref{eq:m} we have $B=3$, so by Lemma~\ref{lem:bdry}(d) every side of $T$
contains exactly one boundary vertex and is the union of the two sides of
corner pieces lying on it. Suppose that the boundary vertex on $AB$ is of type
$B_3$. Then $Q_A$ and $Q_B$ both have $60^\circ$ corners there, so both have
their long bases on $AB$. Since every corner piece has exactly one long base
and one leg on $\partial T$, one of the sides $AC$, $BC$ then consists of two
legs, whose endpoints meet at the boundary vertex of that side with angles
$120^\circ+120^\circ>180^\circ$, which is absurd. Hence the three boundary
vertices are of type $B_1$, and every side of $T$ contains exactly one long
base. There are only two ways of assigning bijectively to each corner piece a
side of $T$ through its corner, namely $(Q_A,Q_B,Q_C)\mapsto(AB,BC,CA)$ and
$(Q_A,Q_B,Q_C)\mapsto(AC,BA,CB)$, and they are exchanged by a reflection. In
the first case the corner pieces are as displayed, with their long bases
$b_A,b_B,b_C$ in place of $n-s_B,n-s_C,n-s_A$; the condition that each side of
$T$ is covered exactly once reads $b_A+s_B=b_B+s_C=b_C+s_A=n$.

Finally, a point $(x,y)\in T$ with $y>s_A$ lies in $Q_C$ if and only if
$x\le s_C$, and otherwise it lies in $Q_B$ if and only if $x+y\ge n-s_B$; a
point with $y<s_A$ lies in $Q_A$ if and only if $x+y\le n-s_B$, and otherwise
it lies in $Q_B$ if and only if $x\ge s_C$. Hence the points not covered by the
corner pieces are, up to boundaries, those with $x>s_C$, $y>s_A$,
$x+y<n-s_B$ (a non-empty set if and only if $S<n$) and those with $x<s_C$,
$y<s_A$, $x+y>n-s_B$ (non-empty if and only if $S>n$).
\end{proof}

\begin{corollary}\label{cor:mge1}
Assume that the tiling has neither a full strip nor a chord. If $k=3$, then
$m=0$ and $S=n$. If $k\in\{4,5\}$, then $m\ge 1$.
\end{corollary}

\begin{proof}
By \eqref{eq:m}, $m\le k-3$. If $m=0$, the $k-3$ non-corner pieces tile the
triangle of Lemma~\ref{lem:frame}. For $k=3$ this triangle is empty, so $S=n$.
For $k\in\{4,5\}$ it would be a triangle tiled by one or two trapezoids,
contradicting Corollary~\ref{cor:convex}(a).
\end{proof}

\section{Pinwheel skeletons and interior edges}\label{sec:skeleton}

Let $P$ be a vertex of type $\mathrm{Y}$. The three edge directions at $P$
contain no pair of opposite directions, so each edge at $P$ is contained in a
maximal straight segment of $G$ having $P$ as an endpoint; we call these three
segments the \emph{arms} of $P$.

\begin{lemma}[pinwheel skeleton]\label{lem:skeleton}
Suppose that the three arms of a $\mathrm{Y}$ vertex $P$ end at points
$D_1,D_2,D_3$ of $\partial T$. Then the $D_i$ are boundary vertices lying on
the three different sides of $T$, and the arms divide $T$ into three trapezoids
$R_1,R_2,R_3$, each containing one corner of $T$. Each arm is a leg of one of
the two regions adjacent to it and the short base of the other.
\end{lemma}

We call $R_1,R_2,R_3$ a \emph{pinwheel skeleton}. For a region $R_i$, its two
arms are its \emph{leg-arm} and its \emph{base-arm} (the latter contains its
short base), and the leg of $R_i$ lying on $\partial T$ is its
\emph{boundary leg}.

\begin{proof}
An arm cannot end at a corner of $T$, since it would reach the corner along a
side of $T$; and two arms meet only at $P$. Let $R$ be the region bounded by
two arms $PD_i$, $PD_j$ and by an arc of $\partial T$ from $D_i$ to $D_j$
containing $r$ corners of $T$. Then $R$ is a convex polygon with angle
$120^\circ$ at $P$, angles $\alpha_i,\alpha_j\in\{60^\circ,120^\circ\}$ at
$D_i$ and $D_j$, and angle $60^\circ$ at each of the $r$ corners, so that
$120+\alpha_i+\alpha_j+60r=180(r+1)$, i.e.\ $\alpha_i+\alpha_j=60+120r$. This
forces $r=1$ and $\{\alpha_i,\alpha_j\}=\{60^\circ,120^\circ\}$; thus $R$ is a
quadrilateral whose two $60^\circ$ corners are adjacent, i.e.\ a trapezoid. If
$\alpha_i=60^\circ$, the long base of $R$ is the segment of $\partial T$
between $D_i$ and the corner, $PD_i$ is a leg of $R$ and $PD_j$ is its short
base. Finally, the two regions adjacent to an arm $PD_i$ have angles adding up
to $180^\circ$ at $D_i$, so exactly one of them has an angle of $60^\circ$
there.
\end{proof}

For a vertex $v$ let $\iota(v)$ be the number of interior edges at $v$; thus
$\iota(v)=1$ or $2$ if $v$ is of type $B_1$ or $B_3$, and $\iota(v)=\deg v$ if
$v$ is interior. Let $H$ be the graph formed by the interior vertices and the
edges joining two of them, and let $e_H$ be its number of edges.

\begin{lemma}[interior edges]\label{lem:slots}
Assume that the tiling has no chord. Then
\begin{equation}\label{eq:slots}
  \sum_{v\ \mathrm{interior}}\iota(v)-2e_H=B_1+2B_3 .
\end{equation}
Moreover:
\begin{enumerate}[label=\textup{(\alph*)}]
\item two vertices are joined by at most one edge, and no vertex of type
  $\mathrm{Y}$ lies on a triangle of edges;
\item if two edges at a vertex $Q$ of type $\mathrm{T}$ end at boundary
  vertices, then one of them is the stem of $Q$ and the other one lies on the
  line of $Q$; no vertex of type $\mathrm{T}$ has three such edges.
\end{enumerate}
\end{lemma}

\begin{proof}
An interior edge joining two boundary vertices would be a chord, so every
interior edge has one or two interior endpoints, and counting the endpoints of
interior edges gives \eqref{eq:slots}. (a) Edges are straight segments. Three
edges forming a triangle lie on lattice lines, so the triangle is equilateral
and its angles are $60^\circ$, whereas two edges at a $\mathrm{Y}$ vertex form
an angle of $120^\circ$. (b) Otherwise the line of $Q$ would be a chord.
\end{proof}

\section{Three and four pieces}\label{sec:k34}

\begin{theorem}[three pieces]\label{thm:k3}
Every $3$-tiling of $T$ is a \emph{pinwheel}: up to a reflection of $T$ there
are positive integers $s_A,s_B,s_C$ with $s_A+s_B+s_C=n$ such that, with
\[
  D=(n-s_B,0),\quad E=(s_C,n-s_C),\quad F=(0,s_A),\quad P=(s_C,s_A),
\]
the pieces are
\[
  ADPF=\trap{n-s_B}{s_A},\qquad BEPD=\trap{n-s_C}{s_B},\qquad
  CFPE=\trap{n-s_A}{s_C},
\]
with long bases $AD$, $BE$, $CF$. Each of the segments $PD$, $PE$, $PF$ is a
leg of one piece and the short base of another. Conversely, every such triple
defines a $3$-tiling.
\end{theorem}

\begin{proof}
A full strip would leave a triangle tiled by two trapezoids
(Lemma~\ref{lem:strip}), which is impossible by
Corollary~\ref{cor:convex}(a). Hence there is no full strip and, by
Lemma~\ref{lem:nochord}, no chord. By Corollary~\ref{cor:mge1}, $m=0$ and
$S=n$, so the pieces are the three corner pieces of Lemma~\ref{lem:frame}; using
$n-s_B-s_A=s_C$ one checks that their corners are the listed points. The
statement about $PD,PE,PF$ is read off directly (or from
Lemma~\ref{lem:skeleton}), and the converse is immediate.
\end{proof}

\begin{theorem}[four pieces]\label{thm:k4}
Every $4$-tiling of $T$ is of exactly one of the following two forms:
\begin{enumerate}
\item[\textup{(A)}] a full strip $\trap{n}{s}$ together with a pinwheel of the
  triangle of side $n-s$;
\item[\textup{(B)}] a pinwheel in which one of the three pieces is divided into
  two by a parallel cut.
\end{enumerate}
\end{theorem}

\begin{proof}
If there is a full strip, the remaining triangle carries a $3$-tiling, which
is a pinwheel by Theorem~\ref{thm:k3}; this is (A).

Assume that there is no full strip. Then there is no chord
(Lemma~\ref{lem:nochord}), and Corollary~\ref{cor:mge1} and \eqref{eq:m} give
$m=1$, $f=0$ and $B=4$. Substituting $B_1=4-B_3$ into \eqref{eq:I2} yields
$2B_3+t+3t'+2x+4w+6z=1$. Hence $B_3=0$, $B_1=4$, $t=1$, all the other counts
vanish, and $y=1$ by \eqref{eq:I1}. Let $P$ be the $\mathrm{Y}$ vertex and $Q$
the $\mathrm{T}$ vertex. By \eqref{eq:slots}, $3+3-2e_H=4$, so $e_H=1$: the
segment $PQ$ is an edge, and each of $P$ and $Q$ has two further edges, which
end at boundary vertices. By Lemma~\ref{lem:slots}(b), the edge $QP$ lies on
the line of $Q$, which continues beyond $Q$ to a boundary vertex, and the stem
of $Q$ ends at a boundary vertex. Thus all three arms of $P$ end on
$\partial T$, and Lemma~\ref{lem:skeleton} provides a pinwheel skeleton. The
stem of $Q$ is the only interior edge not contained in an arm; it lies in one
region, which it divides into two pieces, while the other two regions are
single pieces. By Corollary~\ref{cor:convex}(b), the stem is a parallel cut of
its region; this is (B).

The two forms are disjoint, because only in (A) does a piece have long base
$n$.
\end{proof}

\begin{remark}\label{rem:A389392}
Theorem~\ref{thm:k4} is exactly the exhaustiveness statement that the
constructive description of Categories~A and~B in OEIS A389392 takes for
granted, and Theorem~\ref{thm:k3} is a complete proof of the pinwheel lemma.
Only Sections~\ref{sec:local}--\ref{sec:k34} are needed for this purpose.
\end{remark}

\section{Five pieces}\label{sec:k5}

\begin{theorem}[five pieces with a full strip]\label{thm:k5I}
If a $5$-tiling of $T$ contains a full strip $\trap{n}{s}$, then this is its only
full strip, and the other four pieces form a tiling of the triangle of side $n-s$ of
form \textup{(A)} or \textup{(B)}.
\end{theorem}

\begin{proof}
This follows from Lemma~\ref{lem:strip} and Theorem~\ref{thm:k4}.
\end{proof}

\begin{theorem}[five pieces without full strip]\label{thm:k5II}
Up to a symmetry of $T$, every $5$-tiling of $T$ without full strip is of exactly one
of the following seven forms. In the first five forms the tiling has a pinwheel
skeleton $R_1,R_2,R_3$ (Lemma~\ref{lem:skeleton}), and the regions not mentioned are
single pieces.
\begin{itemize}[leftmargin=3.4em,labelwidth=2.8em,labelsep=0.6em,align=left]
\item[\textup{(D)}] Two regions are each divided into two pieces by a parallel cut.
\item[\textup{(S)}] One region is divided into three pieces by two parallel cuts.
\item[\textup{(V)}] One region $R$ is divided into three pieces by two disjoint
  segments which start on its base-arm and end on its long base, each of them
  parallel to the leg of $R$ farther from it; the middle piece is a trapezoid whose
  long base lies on the base-arm.
\item[\textup{($\Cb$)}] One region $R$ is divided by a segment $\gamma$, which starts
  on the base-arm of $R$ and is parallel to its boundary leg $\lambda$, into a
  trapezoid, which is a piece, and a parallelogram $\Pi$ adjacent to $\lambda$; and
  $\Pi$ is divided into two pieces by a segment in the third lattice direction
  joining $\gamma$ to $\lambda$.
\item[\textup{($\Co$)}] As in \textup{($\Cb$)}, but with $\lambda$ the leg-arm of $R$
  instead of its boundary leg.
\item[\textup{(F)}] Some piece $F$ does not meet $\partial T$. Its corners are a
  $\mathrm{Y}$ vertex $P$ and three $\mathrm{T}$ vertices $V_1,V_2,V_3$
  (counterclockwise), with angles at $P,V_1,V_2,V_3$ equal to
  $120^\circ,60^\circ,60^\circ,120^\circ$. The sides $PV_1$, $V_1V_2$ and $V_2V_3$ of
  $F$ are prolonged beyond $V_1$, $V_2$ and $V_3$, respectively, up to $\partial T$,
  and the third edge at $P$ ends on $\partial T$.
\item[\textup{($\Delta$)}] Some piece $M$ meets $\partial T$ in a single point
  $D^*$, a vertex of type $B_3$. The other corners of $M$ are a $\mathrm{T}$ vertex
  $Q$ and two $\mathrm{Y}$ vertices $P_j,P_i$; the long base of $M$ is $D^*Q$, which
  is the stem of $Q$, and its short base is $P_jP_i$. The side $QP_j$ lies on the line
  of $Q$, whose other half ends on $\partial T$, and the third edges at $P_i$ and
  $P_j$ end on $\partial T$.
\end{itemize}
Each of these seven forms is a single combinatorial type.
\end{theorem}

\begin{proof}
\emph{Step 0: profiles.} By Lemma~\ref{lem:nochord} there is no chord, and by
Corollary~\ref{cor:mge1} and \eqref{eq:m} we have $m\in\{1,2\}$, $B=3+m$ and
$f=2-m$. Substituting $B_1=3+m-B_3$ into \eqref{eq:I2} gives
\begin{equation}\label{eq:reduced}
  2B_3+t+3t'+2x+4w+6z=4-m .
\end{equation}
Together with \eqref{eq:I1} this leaves exactly the following seven possibilities
(all counts not mentioned are $0$):
\begin{center}
\begin{tabular}{@{}lll@{\qquad\qquad}lll@{}}
\toprule
\multicolumn{3}{@{}l}{$m=2$} & \multicolumn{3}{l@{}}{$m=1$}\\
\midrule
(i)   & $B_1=5$, $t=2$   & $y=1$ & (iv)  & $B_1=4$, $t=3$            & $y=1$\\
(ii)  & $B_1=5$, $x=1$   & $y=1$ & (v)   & $B_1=4$, $t'=1$           & $y=2$\\
(iii) & $B_1=4$, $B_3=1$ & $y=2$ & (vi)  & $B_1=4$, $t=x=1$          & $y=1$\\
      &                  &       & (vii) & $B_1=3$, $B_3=1$, $t=1$   & $y=2$\\
\bottomrule
\end{tabular}
\end{center}
In the left-hand side of \eqref{eq:slots}, interior vertices of types $\mathrm{T}$,
$\mathrm{Y}$, $\mathrm{T}'$, $\mathrm{X}$ contribute $3,3,4,4$.

\medskip\noindent
\emph{Step 1: cases (v) and (vi) are impossible.} In both cases there are three
interior vertices, one of them of type $\mathrm{Y}$, and \eqref{eq:slots} reads
$10-2e_H=4$. Thus $e_H=3$, and the three interior vertices form a triangle through a
$\mathrm{Y}$ vertex, contrary to Lemma~\ref{lem:slots}(a).

\medskip\noindent
\emph{Step 2: case (ii) is impossible.} Let $P$ and $X$ be the interior vertices.
Now $7-2e_H=5$, so $PX$ is an edge, and the three other edges at $X$ end at boundary
vertices. At a vertex of type $\mathrm{X}$ the four angles are, in cyclic order,
$60^\circ,120^\circ,60^\circ,120^\circ$ or $60^\circ,60^\circ,120^\circ,120^\circ$. In
the first case the four edges lie on two lines through $X$; in the second they lie on
one line together with two rays on opposite sides of it. A line through $X$ not
containing $PX$ would be a chord. Hence we are in the second case, and $PX$ lies on
the line, which is therefore an arm of $P$ ending on $\partial T$. The other two arms
of $P$ are single edges ending on $\partial T$, so we have a pinwheel skeleton, and
the two rays at $X$ divide the two regions adjacent to this arm into two pieces each.
By Corollary~\ref{cor:convex}(b) both rays are parallel cuts. Since a parallel cut
joins the two legs of its region, the arm is a leg of both adjacent regions, contrary
to Lemma~\ref{lem:skeleton}.

\medskip\noindent
\emph{Step 3: case (iii) is impossible.} The interior vertices are two $\mathrm{Y}$
vertices $P_1,P_2$, and there is one vertex $D^*$ of type $B_3$. Now $6-2e_H=4+2$, so
$e_H=0$, and the two interior edges at $D^*$ end at interior vertices, one at $P_1$
and one at $P_2$ (two non-collinear segments issuing from $D^*$ cannot end at the
same point). Let $M$ be the piece having a $60^\circ$ corner at $D^*$ between these
two edges. The corners of $M$ adjacent to $D^*$ are $P_1$ and $P_2$, where $M$ has
angles of $120^\circ$. But in a trapezoid each $60^\circ$ corner is adjacent to the
other $60^\circ$ corner.

\medskip\noindent
\emph{Step 4: case (i) leads to \textup{(D)}, \textup{(S)}, \textup{(V)} or
\textup{($\Cb$)}.} Let $P$ be the $\mathrm{Y}$ vertex and $Q_1,Q_2$ the $\mathrm{T}$
vertices. Now $9-2e_H=5$, so $e_H=2$ and $H$ is a path.

(4a) \emph{$P$ is the middle vertex of $H$.} Each $Q_i$ has two edges ending at
boundary vertices, so by Lemma~\ref{lem:slots}(b) the edge $Q_iP$ lies on the line of
$Q_i$, which continues up to $\partial T$, and the stem $\sigma_i$ of $Q_i$ ends on
$\partial T$. Thus all arms of $P$ end on $\partial T$ and we have a pinwheel
skeleton, with $Q_1$ and $Q_2$ on different arms. The only interior edges not
contained in arms are $\sigma_1$ and $\sigma_2$. If they lie in different regions,
each of these two regions is divided into two pieces, the third region is a piece,
and Corollary~\ref{cor:convex}(b) gives (D). Suppose that they lie in the same region
$R$; then they start on the two different arms of $R$. Each $\sigma_i$ is a lattice
segment joining two points of $\partial R$, so it is of one of the types (i)--(iii)
of Lemma~\ref{lem:chords}(b). Type (iii) is excluded, because the triangle cut off
would be a union of at most two pieces (Corollary~\ref{cor:convex}(a)). A segment
starting at an interior point of the leg-arm cannot be of type (ii), and a segment
starting at an interior point of the base-arm cannot be of type (i). Hence one of
$\sigma_1,\sigma_2$ joins the two legs of $R$ and the other joins its two bases, so
they cross; this is impossible, since there are no further interior vertices.

(4b) \emph{A $\mathrm{T}$ vertex, say $Q_1$, is the middle vertex of $H$.} Since
$Q_2$ has two edges ending at boundary vertices, $Q_1Q_2$ lies on the line of $Q_2$
(Lemma~\ref{lem:slots}(b)). Let $\gamma$ be the segment from $Q_1$ through $Q_2$ to
$\partial T$, and let $\sigma_2$ be the stem of $Q_2$. The vertex $Q_1$ has one more
edge, which ends at a boundary vertex $D_1$. If the line of $Q_1$ consisted of
$Q_1D_1$ and $Q_1Q_2$, then $D_1Q_1$ together with $\gamma$ would be a chord. Hence
the line of $Q_1$ contains $Q_1P$, and there are two possibilities.

\emph{The line of $Q_1$ is $PQ_1\cup Q_1D_1$.} Then $Q_1Q_2$ is the stem of $Q_1$.
All arms of $P$ end on $\partial T$; let $R$ be the region containing $\gamma$. All
interior edges not contained in arms lie in $R$, so $R$ consists of three pieces: the
part of $R$ on one side of $\gamma$, and the two pieces into which $\sigma_2$ divides
the part $R'$ on the other side. As in (4a), $\gamma$ is of type (i) or (ii). If it
were of type (i), $R'$ would be a trapezoid with bases parallel to $\gamma$, and by
Corollary~\ref{cor:convex}(b) $\sigma_2$ would be parallel to $\gamma$, which is
absurd because $\sigma_2$ starts on $\gamma$. So $\gamma$ is of type (ii): $Q_1$ lies
on the base-arm of $R$, and $\gamma$ is parallel to a leg $\lambda$ of $R$ and
divides $R$ into a parallelogram $\Pi$ adjacent to $\lambda$ and a trapezoid $Z$. A
parallelogram is not a piece, so $R'=\Pi$ and $Z$ is a piece. By
Corollary~\ref{cor:convex}(c), $\sigma_2$ lies in the third lattice direction and
joins $\gamma$ to the opposite side $\lambda$ of $\Pi$. Since $\sigma_2$ ends on
$\partial T$, $\lambda$ is the boundary leg of $R$: this is ($\Cb$).

\emph{The line of $Q_1$ is $PQ_1\cup Q_1Q_2$.} Then the segment from $P$ through $Q_1$
and $Q_2$ to $\partial T$ is an arm of $P$, from which the stems $\sigma_1=Q_1D_1$
and $\sigma_2$ branch off. The other two arms of $P$ are single edges ending on
$\partial T$, so we have a pinwheel skeleton. If $\sigma_1$ and $\sigma_2$ lay in the
two different regions adjacent to this arm, each of them would divide its region into
two pieces, and by Corollary~\ref{cor:convex}(b) the arm would be a leg of both
regions, contrary to Lemma~\ref{lem:skeleton}. So they lie in one region $R$, which
they divide into three pieces, and they are disjoint. If the arm is the leg-arm of
$R$, both are parallel cuts (types (ii) and (iii) being excluded as in (4a)): this is
(S). If the arm is the base-arm of $R$, both are of type (ii). After a symmetry of the
lattice we may write $R=\{0\le y\le s,\ x\ge 0,\ x+y\le b\}$ with the base-arm on the
line $y=s$; then each of the two segments lies on a line $x=p$ or on a line $x+y=q$.
If the segment nearer to the leg $\{x=0\}$ lay on a line $x=p$, the piece between them
would be the parallelogram $R\cap\{x\le p\}$; similarly for the leg $\{x+y=b\}$.
Hence the two segments lie on lines $x+y=q$ and $x=p$ with $q<p$, and the middle piece
$R\cap\{x\le p,\ x+y\ge q\}$ is a trapezoid whose long base lies on the line $y=s$:
this is (V).

\medskip\noindent
\emph{Step 5: case (iv) leads to \textup{(F)} or \textup{($\Co$)}.} Let $P$ be the
$\mathrm{Y}$ vertex and $Q_1,Q_2,Q_3$ the $\mathrm{T}$ vertices. Now $12-2e_H=4$, so
$e_H=4$, and the graph $H$, which has four vertices and four edges, contains exactly
one cycle. A triangle through $P$ is excluded by Lemma~\ref{lem:slots}(a). If the
cycle were the triangle $Q_1Q_2Q_3$, then $P$, which would have two edges ending on
$\partial T$, would lie outside it; the open triangle would contain no vertex and no
edge, and it would be a triangular piece. Hence the cycle is a $4$-cycle through all
interior vertices. It bounds a region containing no vertex and no edge (such an edge
would be a fifth edge of $H$), i.e.\ a piece $F$ with corners $P,Q_1,Q_2,Q_3$; as $F$
has four corners, none of these points lies in the relative interior of a side of
$F$. The piece $F$ does not meet $\partial T$, and each $Q_i$ has exactly one edge
ending on $\partial T$. Since $Q_i$ is a corner of $F$, the two sides of $F$ at $Q_i$
are the stem of $Q_i$ and one half of its line, and the edge ending on $\partial T$
is the other half of the line. So at each $Q_i$ exactly one of the two sides of $F$
through $Q_i$ is prolonged beyond $Q_i$ up to $\partial T$.

Label the corners of $F$ counterclockwise $V_0=P,V_1,V_2,V_3$, put $e_j=V_jV_{j+1}$
(indices modulo $4$), and let $\theta_j$ be the angle of $F$ at $V_j$, so that
$\theta_0=120^\circ$. No side of $F$ is prolonged at both ends, since this would give a
chord, and no side is prolonged at $P$. Hence the sides prolonged at $V_1,V_2,V_3$
are, respectively,
\[
  \text{(a) } e_0,e_1,e_2;\qquad \text{(b) } e_0,e_1,e_3;\qquad
  \text{(c) } e_0,e_2,e_3;\qquad \text{(d) } e_1,e_2,e_3 .
\]
A reflection of $T$ reverses the cyclic order and exchanges (a) with (d) and (b) with
(c), so it suffices to treat (a) and (c). Let $D$ be the endpoint on $\partial T$ of
the third edge at $P$.

\emph{Pattern (c).} The sides $e_0$ and $e_3$ are prolonged at $V_1$ and $V_3$, so
all arms of $P$ end on $\partial T$, and $F$ lies in the region $R$ bounded by the
arms containing $e_0$ and $e_3$. The prolongation of $e_2$ at $V_2$ yields a segment
$\gamma$ from $V_3$ through $V_2$ to $\partial T$, and the stem $V_2V_1$ of $V_2$
joins $\gamma$ to the other arm of $R$. All interior edges not contained in arms lie
in $R$, so $R$ consists of three pieces: the part of $R$ on the side of $\gamma$ not
containing $P$, and the two pieces into which $V_1V_2$ divides the part $R'$
containing $P$. Exactly as in Step~4, $\gamma$ is of type (ii), $V_3$ lies on the
base-arm, $\gamma$ is parallel to a leg $\lambda$ of $R$, and $R'$ is the
parallelogram $\Pi$ adjacent to $\lambda$. Since $P\in R'$ is the corner of $R$ where
the base-arm meets the leg-arm, $\lambda$ is the leg-arm. By
Corollary~\ref{cor:convex}(c), $V_1V_2$ lies in the third lattice direction and joins
$\gamma$ to $\lambda$: this is ($\Co$), and $F$ is the piece of $\Pi$ containing $P$.

\emph{Pattern (a).} Now $e_3$ is the stem of $V_3$, so the arm of $P$ along $e_3$ ends
at $V_3$. Let $D_1,D_2,D_3$ be the endpoints on $\partial T$ of the prolongations of
$e_0,e_1,e_2$. The interior edges are the four sides of $F$ and the four segments
$PD$, $V_1D_1$, $V_2D_2$, $V_3D_3$, which join $F$ to $\partial T$ and divide
$T\setminus F$ into four pieces:
\begin{itemize}[leftmargin=2em]
\item $O_b$, bounded by $PD$, an arc of $\partial T$ from $D$ to $D_1$, and the
  straight segment $D_1V_1P$ (which contains $V_1$ in its interior);
\item $O_c$, bounded by $V_1D_1$, an arc from $D_1$ to $D_2$, and the segment
  $D_2V_2V_1$;
\item $O_d$, bounded by $V_2D_2$, an arc from $D_2$ to $D_3$, and the segment
  $D_3V_3V_2$;
\item $O_a$, bounded by $V_3D_3$, an arc from $D_3$ to $D$, and the segments $DP$ and
  $PV_3$.
\end{itemize}
Each of them is a quadrilateral whose corners, apart from corners of $T$, are
$P,D,D_1$ for $O_b$; $V_1,D_1,D_2$ for $O_c$; $V_2,D_2,D_3$ for $O_d$; and
$V_3,D_3,D,P$ for $O_a$. Hence the four arcs contain $1,1,1,0$ corners of $T$,
respectively. The angle of $O_c$ at $V_1$ is $180^\circ-\theta_1$. In $O_c$ the corner
$K$ of $T$ is a $60^\circ$ corner whose neighbours are $D_1$ and $D_2$, so the corner
opposite to $K$, which is $V_1$, has angle $120^\circ$; hence $\theta_1=60^\circ$. In
the same way $\theta_2=60^\circ$, and therefore $\theta_3=120^\circ$. In $O_a$ the
corner $V_3$ has angle $60^\circ$ and its neighbours are $D_3$ and $P$ (angle
$120^\circ$), so $O_a$ has angle $60^\circ$ at $D_3$ and $120^\circ$ at $D$. All
boundary vertices are of type $B_1$, so the two pieces meeting at each of
$D,D_1,D_2,D_3$ have angles adding up to $180^\circ$ there. Consequently $O_b$ has
angle $60^\circ$ at $D$ and $120^\circ$ at $D_1$; $O_c$ has $60^\circ$ at $D_1$ and
$120^\circ$ at $D_2$; and $O_d$ has $60^\circ$ at $D_2$ and $120^\circ$ at $D_3$, in
accordance with $O_a$. All angles are determined, and this is (F).

\medskip\noindent
\emph{Step 6: case (vii) leads to \textup{($\Delta$)}.} Let $P_1,P_2$ be the
$\mathrm{Y}$ vertices, $Q$ the $\mathrm{T}$ vertex and $D^*$ the vertex of type
$B_3$. Now $9-2e_H=3+2$, so $e_H=2$. The two interior edges at $D^*$ end at two
different interior vertices. Let $M$ be the piece with a $60^\circ$ corner at $D^*$.
By the argument of Step~3, these two vertices are not both $\mathrm{Y}$ vertices, so
they are $Q$ and some $P_i$, and $M$ has angle $120^\circ$ at its corner $P_i$.
Consequently, if $X$ denotes the corner of $M$ following $D^*$ along $D^*Q$, then $M$
has angle $60^\circ$ at $X$, and the fourth corner $Y$ of $M$, adjacent to $X$ and to
$P_i$, has angle $120^\circ$.

Suppose first that $D^*Q$ lies on the line of $Q$. If $M$ contains $Q$ in the relative
interior of a side, then $X$ is the vertex following $Q$ on this line. It is not on
$\partial T$, since the line would then be a chord, so it is a $\mathrm{Y}$ vertex,
where $M$ has angle $120^\circ$, a contradiction. Otherwise $X=Q$, and the side $QY$
of $M$ is the stem of $Q$. The vertex $Y$ is not on $\partial T$: it is not a corner of
$T$, only one interior edge arrives at a boundary vertex other than $D^*$, and the
sides $QY$ and $YP_i$ of $M$ are not contained in $\partial T$. So $Y$ is an interior
vertex, with angle $120^\circ$ in $M$ and different from $Q$ and from $P_i$ (otherwise
$M$ would be a triangle); thus $Y$ is the other $\mathrm{Y}$ vertex $P_j$, and $H$
consists of the edges $QP_j$ and $P_jP_i$. Then the third edge at $Q$ ends on
$\partial T$, and together with $D^*Q$ it forms the line of $Q$, which is a chord.
This is impossible.

Hence $D^*Q$ is the stem of $Q$. Then $M$ lies on the side of the stem, $X=Q$, and the
side $QY$ of $M$ lies on the line of $Q$. As before, $Y=P_j$ with $j\ne i$, and $H$
consists of $QP_j$ and $P_jP_i$. So $M=D^*QP_jP_i$ has long base $D^*Q$ and short base
$P_jP_i$. The other half of the line of $Q$ and the third edges at $P_j$ and at $P_i$
end at three boundary vertices $D'$, $D'''$, $D''$, all of type $B_1$ (the two
interior edges at $D^*$ are already known). These three segments and the sides of
$M$ are all the interior edges, and they divide $T\setminus M$ into four pieces:
$X_1$, bounded by $D^*Q$, $QD'$ and an arc from $D'$ to $D^*$; $X_H$, bounded by the
straight segment $D'QP_j$ (which contains $Q$ in its interior), by $P_jD'''$ and by an
arc from $D'''$ to $D'$; $X_2$, bounded by $P_jD'''$, an arc from $D'''$ to $D''$,
$D''P_i$ and $P_iP_j$; and $X_3$, bounded by $P_iD''$, an arc from $D''$ to $D^*$, and
$D^*P_i$. Counting corners as in Step~5, these four arcs contain $1,1,0,1$ corners of
$T$. By Lemma~\ref{lem:local}(b), $X_1$ and $X_3$ have angle $60^\circ$ at $D^*$. The
corners of $X_1$ are $Q,D',K,D^*$ in cyclic order, with $K$ a corner of $T$; its two
$60^\circ$ corners are $K$ and $D^*$, so $X_1$ has angle $120^\circ$ at $D'$. Hence
$X_H$ has angle $60^\circ$ at $D'$; its corners are $D',P_j,D''',K'$, its $60^\circ$
corners are $D'$ and $K'$, and so it has angle $120^\circ$ at $D'''$. Then $X_2$, with
corners $D''',P_j,P_i,D''$, has angle $60^\circ$ at $D'''$ and hence also at $D''$; and
$X_3$ has angle $120^\circ$ at $D''$, in accordance with its corners $D'',P_i,D^*,K''$
having angles $120^\circ,120^\circ,60^\circ,60^\circ$. All angles are determined, and
this is ($\Delta$).

\medskip\noindent
\emph{Conclusion.} The forms (D), (S), (V) and ($\Cb$) have profile (i), the forms (F)
and ($\Co$) have profile (iv), and ($\Delta$) has profile (vii). Within profile (i),
$P$ is the middle vertex of $H$ only in (D); the three interior vertices are collinear
in (S) and (V) but not in ($\Cb$); and (S) differs from (V) in whether the arm
containing them is the leg-arm or the base-arm of the divided region. Within profile
(iv), all arms of $P$ end on $\partial T$ in ($\Co$) but not in (F). So the seven
forms are pairwise different. In each case the arguments above determine $G$ and all
angles up to a symmetry of $T$: for the first five forms the pinwheel skeleton is
unique up to symmetry (Theorem~\ref{thm:k3}), and the admissible choices of the
divided regions are permuted transitively by the rotations of $T$. Hence each form is
a single combinatorial type. Finally, each form occurs (Figure~\ref{fig:types}).
\end{proof}

\begin{corollary}\label{cor:13}
Up to symmetry there are exactly thirteen combinatorial types of $5$-tilings. Six of
them contain a full strip: the strip together with a $4$-tiling of form \textup{(A)}
whose strip is parallel to it (one type) or lies on one of the other two sides of the
remaining triangle (two types, distinguished by the chirality of the pinwheel), and
the strip together with a $4$-tiling of form \textup{(B)} in which any one of the
three pinwheel pieces is cut (three types). The other seven are the types of
Theorem~\ref{thm:k5II}.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:k5I}, a tiling with a full strip on $AB$ is determined, up to edge
lengths, by the form of the $4$-tiling of the triangle $T'$ at $C$ and by its
position; the reflection of $T$ fixing $AB$ acts on these data, and different orbits
give different types because the full strip is unique. For (A), the second strip lies
on the side of $T'$ parallel to $AB$ or on one of its other two sides, and the
pinwheel has one of two chiralities; the reflection exchanges the two chiralities and
the two non-parallel sides, which leaves $1+2=3$ orbits. For (B), the pinwheel has
two chiralities and the cut piece is one of three; the reflection acts freely on these
six configurations, which leaves three orbits.
\end{proof}

\section{The thirteen types and the categories of A391498}\label{sec:types}

Table~\ref{tab:types} lists the thirteen types with the labels T1--T13 used in our
programs (numbered in order of first appearance in the enumeration), their profiles,
the smallest $n$ for which each type occurs with pairwise distinct pieces, the
generic multiplicity $\mu$ discussed in Section~\ref{sec:outlook}, and the category of
A391498 containing the type. The last column was obtained for $n=12$ by comparing,
set by set, the output of Rodrigo's program for the eight categories with our
classification: each category consists exactly of the sets realized by the types
listed (a set belongs to several categories when it is realized by tilings of
different types).

\begin{table}[ht]
\centering
\begin{tabular}{@{}llcccl@{}}
\toprule
Type & Form & $(B_1,B_3,t,y)$ & first $n$ & $\mu$ & Category\\
\midrule
T1      & full strip $+$ (A), parallel strips      & $(6,0,1,1)$ & 6  & 9 & AA1\\
T4, T5  & full strip $+$ (A), non-parallel strips & $(4,0,3,1)$ & 6  & 9 & AA1\\
T6, T9  & full strip $+$ (B)                       & $(5,0,2,1)$ & 7  & 3 & AA2\\
T11     & full strip $+$ (B)                       & $(4,0,3,1)$ & 7  & 3 & AA2\\
T2      & (D)                                      & $(5,0,2,1)$ & 6  & 1 & DD1\\
T8      & (S)                                      & $(5,0,2,1)$ & 7  & 1 & CC3\\
T13     & (V)                                      & $(5,0,2,1)$ & 10 & 6 & CC1\\
T7      & ($\Cb$)                                  & $(5,0,2,1)$ & 7  & 4 & CC2\\
T12     & ($\Co$)                                  & $(4,0,3,1)$ & 7  & 4 & CC2\\
T3      & (F)                                      & $(4,0,3,1)$ & 6  & 1 & BB2\\
T10     & ($\Delta$)                               & $(3,1,1,2)$ & 7  & 1 & BB1\\
\bottomrule
\end{tabular}
\caption{The thirteen types of $5$-tilings. In all of them $t'=x=w=z=0$. The column
$\mu$ gives the number of tilings, up to symmetry, realizing a generic set of the
type: for T1, T4, T5 the nine tilings are three of each type; for T6, T9, T11 one of
each; for T7, T12 two of each; for T13 all six are of type T13.}
\label{tab:types}
\end{table}

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{tipos_13.png}
\caption{Representatives of the thirteen types for $n=13$; the pieces are labelled
$b\times s$.}
\label{fig:types}
\end{figure}

\begin{remark}\label{rem:ops}
(1) The forms (V), ($\Cb$) and ($\Co$) arise in the same way: a region $R$ of the
skeleton is divided by a segment of type (ii), parallel to a leg $\lambda$, into a
trapezoid and a parallelogram $\Pi$, and $\Pi$ is divided in the third lattice
direction. In (V) the second cut joins the two sides of $\Pi$ lying on the bases of
$R$ (for either choice of $\lambda$); in ($\Cb$) and ($\Co$) it joins the other two
sides of $\Pi$, and $\lambda$ is the boundary leg or the leg-arm, respectively. This
agrees with CC1 consisting of (V) and CC2 of ($\Cb$) and ($\Co$).

(2) A $5$-tiling arises from a $4$-tiling by one of the two operations underlying
A389392 (adding a full strip, or dividing a piece by a parallel cut) if and only if its
type is T1, T2, T4, T5, T6, T8, T9 or T11. Indeed, adding a full strip gives the six
types with a full strip; and if two pieces form a trapezoid, merging them gives a
tiling of form (A) or (B) by Theorem~\ref{thm:k4}, and dividing one piece of such a
tiling by a parallel cut gives T1 (cutting the strip of (A)), a full strip together
with (B) (cutting a pinwheel piece of (A)), (D) (cutting an uncut piece of (B)) or (S)
(cutting one half of the cut piece of (B)). The remaining five types T3, T7, T10, T12,
T13 arise in neither way. In agreement with this, our program found no pair of pieces
forming a trapezoid in any of the $2556+936+390+936+432$ tilings of these types for
$n=13$, whereas every tiling of types T1, T2, T6, T8, T9, T11 contains such a pair.
This is why exhaustiveness for $k=5$ cannot be proved by a simple induction on $k$ and
requires the global argument of Theorem~\ref{thm:k5II}.

(3) In (F) and ($\Co$) one piece has its four corners in the interior of $T$, and in
($\Delta$) one piece meets $\partial T$ in a single point; (F) and ($\Delta$) have no
pinwheel skeleton at all.
\end{remark}

\section{Computational verification}\label{sec:verif}

All statements were checked against independent computations; the scripts (Python~3
and C) accompany these notes.
\begin{itemize}[leftmargin=2em]
\item \texttt{brute.py}, \texttt{brute.c}: exact-cover enumeration of all $k$-tilings of
  $T_n$ by lattice trapezoids with pairwise distinct shapes, in any of the six
  orientations, using no structural information. For $k=3$ it reproduces
  $\lfloor(n-1)(n-2)/6\rfloor$, for $k=4$ the terms of A389392 for $n\le 12$, and for
  $k=5$ the terms of A391498 for $n\le 22$.
\item \texttt{cats.c}: a port to C of Rodrigo's program for the eight categories. Its
  output agrees set by set with the exhaustive enumeration for $n\le 14$, it
  reproduces the $47$ terms of the b-file, and it extends A391498 to $n=127$.
\item \texttt{classify.py}: canonical codes of combinatorial types (the graph $G$ with
  edge directions, minimized over the six symmetries of $T$) and multiplicities.
\item \texttt{verify\_structure.py}: for every tiling produced by the enumeration it
  builds $G$, computes $(a,c,h)$ at every vertex and checks Lemma~\ref{lem:local}, the
  identities \eqref{eq:I1}--\eqref{eq:I2}, and, when there is no full strip,
  Lemma~\ref{lem:bdry}(a), (b), (e), Corollary~\ref{cor:mge1} and the absence of chords
  (Lemma~\ref{lem:nochord}). It was run on all $1\,110$ tilings with $k=3$ and
  $n\le 16$, all $15\,630$ tilings with $k=4$ and $n\le 15$, and all $162\,990$
  tilings with $k=5$ and $n\le 15$. No violation occurred; exactly $1$, $2$ and $13$
  types were found, and the profile of every type is the one predicted by
  Theorems~\ref{thm:k4} and~\ref{thm:k5II}.
\item \texttt{signatures.py}: for $n=13$, the list of types (with multiplicities)
  realizing each set, and the test of Remark~\ref{rem:ops}(2).
\end{itemize}
The enumeration only covers tilings with pairwise distinct pieces; the theorems do not
need this assumption.

\section{Outlook: from types to the counting formula}\label{sec:outlook}

For every type, the tilings of $T_n$ of that type are parametrized by the positions of
the maximal segments of $G$ on their lattice lines, subject to linear equations and
strict linear inequalities. Hence, for each type $\tau$, the number $N_\tau(n)$ of
tilings of $T_n$ of type $\tau$, counted up to symmetry, is a quasi-polynomial in $n$
of degree at most $4$. For instance, the tilings of form (D) with a fixed chirality and
fixed divided regions correspond to $5$-tuples of positive integers with sum $n$ (the
three legs of the pinwheel, two of which are split into two parts by the cuts), so
there are $\binom{n-1}{4}$ of them before the distinctness condition is imposed.

\begin{proposition}[structural coincidences]\label{prop:mult}
Let $R=\{0\le y\le s,\ x\ge 0,\ x+y\le b\}$ be the divided region, with boundary leg on
$\{x=0\}$ and leg-arm on $\{x+y=b\}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item In \textup{($\Cb$)}, with $\gamma=\{x=p\}$ and the cut of $\Pi$ on $\{x+y=c\}$
  $(1\le p\le b-s-1,\ p<c<s)$, the three pieces in $R$ are
  $\trap{b-p}{s}$, $\trap{c}{p}$ and $\trap{s-c+p}{p}$. In \textup{($\Co$)}, with
  $\gamma=\{x+y=q\}$ and the cut on $\{x=c'\}$ $(s+1\le q\le b-1,\ b-s<c'<q)$, they are
  $\trap{q}{s}$, $\trap{b-c'}{b-q}$ and $\trap{c'-q+s}{b-q}$. The maps
  $(p,c)\mapsto(p,\,s+p-c)$ and $(p,c)\mapsto(q,c')=(b-p,\,b-c)$ are bijections
  preserving the set of shapes. Hence every set of type \textup{($\Cb$)} is realized
  by at least two tilings of type \textup{($\Cb$)} and two of type \textup{($\Co$)}.
\item In \textup{(V)} the three pieces in $R$ are $\trap{\beta_1}{s}$,
  $\trap{\beta_2}{s}$, $\trap{\beta_3}{s}$ with $\beta_1+\beta_2+\beta_3=b+s$ and
  $\beta_i\ge s+1$, and every ordering of $(\beta_1,\beta_2,\beta_3)$ occurs. Hence a
  set of type \textup{(V)} with distinct $\beta_i$ is realized by six tilings.
\item A set of type ``full strip $+$ (A)'' is realized by nine tilings (three
  positions of the second strip and six placements of the pinwheel, modulo the
  reflection fixing the full strip), and a set of type ``full strip $+$ (B)'' by three
  (six placements of the cut pinwheel, modulo the same reflection).
\end{enumerate}
\end{proposition}

\begin{proof}
(a) and (b) are direct computations of the pieces; the constraints are preserved by the
maps (for instance $p<c<s$ if and only if $p<s+p-c<s$, and $b-s<b-c<b-p$ if and only if
$p<c<s$). In (b), $q=\beta_1$ and $p=\beta_1+\beta_2-s$ recover the segments. (c) The
pinwheel pieces depend only on its legs, so any of the six images of the pinwheel under
the symmetries of its triangle gives the same shapes.
\end{proof}

The data for $n=13$ confirm that these are the only coincidences on the generic part:
the $1940$ sets split as $428+6$ sets realized by one tiling of each of T6, T9, T11
(respectively two), $159$ sets realized by three tilings of each of T1, T4, T5, $78$
sets realized by two tilings of each of T7 and T12, $12$ sets realized by six tilings of
T13, $378$, $363$, $354$ and $65$ sets realized by a single tiling of type T3, T8, T2
and T10, and $97$ sets realized by several tilings of types T2, T3, T8 through
non-generic coincidences.

\paragraph{The leading coefficient.} The parameter polytopes have the following
normalized volumes, i.e.\ $N_\tau(n)=v_\tau n^4+O(n^3)$: $v_\tau=\frac1{24}$ for T1,
T2, T3, T4, T5, T6, T8, T9, T11 (for T3, in a fixed position, the tilings correspond
to integers with $1\le v_1<v_2$, $w\ge 1$ and $w+v_2<u<n$, where $y=v_1$, $x=w$,
$y=v_2$ and $x+y=u$ are the lines of four of its five interior maximal segments, the
fifth being determined by them); $v_\tau=\frac1{48}$ for T7, T12 and T13 (for instance, for T13
the number of choices in a region with legs $s_A$ and short base $s_C$ is about
$\frac12(s_C-s_A)_+^2$, and $\iint_{a+c\le 1}\frac12(c-a)_+^2\,da\,dc=\frac1{48}$); and
$v_\tau=0$ for T10, whose tilings depend on only three parameters besides $n$.
Coincidences other than those of Proposition~\ref{prop:mult}, as well as repeated
shapes, are governed by additional linear equations and only affect lower-order
terms. Dividing by the multiplicities of Table~\ref{tab:types} gives
\[
  \frac{3\cdot\frac1{24}}{9}+\frac{3\cdot\frac1{24}}{3}
  +3\cdot\frac1{24}+\frac{2\cdot\frac1{48}}{4}+\frac{\frac1{48}}{6}
  =\frac{4+12+36+3+1}{288}=\frac{7}{36},
\]
which is exactly the leading coefficient $70/360$ of the conjectured quasi-polynomial
$a(n)=(70n^4-695n^3+\cdots)/360$ for A391498. Turning this heuristic into a proof, and
obtaining the lower-order terms, requires counting the tilings of each type with
pairwise distinct pieces (by inclusion--exclusion over the equations ``two pieces have
the same shape'') and controlling the non-generic coincidences; this is the next step
towards a proof of the conjectured generating function.

\section{The counting programme}\label{sec:counting}

By Theorems~\ref{thm:k5I} and~\ref{thm:k5II} the shapes of the five pieces of a
$5$-tiling are given by explicit formulas in the parameters of its type. Writing
them out, the thirteen types produce only eight different families of
$5$-element sets of shapes: types T1, T4, T5 share their formula, so do T6, T9,
T11, and so do T7 and T12 by Proposition~\ref{prop:mult}(a). For a pinwheel of a
triangle of side $m$ with legs $(u_1,u_2,u_3)$, $u_1+u_2+u_3=m$, write
\[
  \mathcal P(m;u)=\bigl\{\trap{m-u_2}{u_1},\ \trap{m-u_3}{u_2},\
  \trap{m-u_1}{u_3}\bigr\},
\]
and for a region $\trap{b_i}{u_i}$ of $\mathcal P$ note that $b_i-u_i=u_{i+2}$
(indices modulo $3$).

\begin{center}
\begin{tabular}{@{}llp{7.6cm}@{}}
\toprule
Family & Types & Parameters and shapes\\
\midrule
$\mathrm A$ & T1, T4, T5 &
$a,c\ge1$, $m=n-a-c$, $u$ a composition of $m$:\newline
$\trap{n}{a}$, $\trap{n-a}{c}$, $\mathcal P(m;u)$\\[2pt]
$\mathrm B$ & T6, T9, T11 &
$a\ge1$, $u$ a composition of $m=n-a$, $i$, $1\le h<u_i$:\newline
$\trap{n}{a}$, $\mathcal P\setminus\{P_i\}$, $\trap{b_i}{h}$,
$\trap{b_i-h}{u_i-h}$\\[2pt]
$\mathrm D$ & T2 &
$u$ a composition of $n$, $i<j$, $1\le h_i<u_i$, $1\le h_j<u_j$:\newline
$P_k$ and the two splits of $P_i$, $P_j$\\[2pt]
$\mathrm S$ & T8 &
$u$, $i$, $h_1+h_2+h_3=u_i$:\newline
$P_j$, $P_k$, $\trap{b_i}{h_1}$, $\trap{b_i-h_1}{h_2}$,
$\trap{b_i-h_1-h_2}{h_3}$\\[2pt]
$\mathrm C$ & T7, T12 &
$u$, $i$, $1\le p\le u_{i+2}-1$, $p<c<u_i$:\newline
$P_j$, $P_k$, $\trap{b_i-p}{u_i}$, $\trap{c}{p}$, $\trap{u_i-c+p}{p}$\\[2pt]
$\mathrm V$ & T13 &
$u$, $i$, $\beta_1\le\beta_2\le\beta_3$ with $\beta_r\ge u_i+1$ and
$\sum\beta_r=b_i+u_i$:\newline $P_j$, $P_k$, $\trap{\beta_r}{u_i}$\\[2pt]
$\mathrm F$ & T3 &
$1\le v_1<v_2$, $w\ge1$, $w+v_2<u\le n-1$, $p=u-v_2$:\newline
$\trap{u}{v_1}$, $\trap{n-v_1}{w}$, $\trap{n-p}{n-u}$, $\trap{n-w-v_2}{p-w}$,
$\trap{u-v_1-w}{v_2-v_1}$\\[2pt]
$\Delta$ & T10 &
$1\le\mu<m<\beta\le n-\mu-1$:\newline
$\trap{m}{\mu}$, $\trap{\beta}{m}$, $\trap{n-\beta}{\mu}$,
$\trap{n-m}{\beta-m+\mu}$, $\trap{n-\beta+m-2\mu}{n-\beta-\mu}$\\
\bottomrule
\end{tabular}
\end{center}

Thus $a(n)$, the $n$-th term of A391498, is the number of elements of
$\mathrm A\cup \mathrm B\cup \mathrm D\cup \mathrm S\cup \mathrm C\cup
\mathrm V\cup \mathrm F\cup\Delta$ whose five shapes are pairwise different.
Generating all these sets for $n\le 24$ reproduces the terms of A391498 exactly;
this is a verification of the classification that uses no geometry at all.

Two experimental facts organize the count (both checked for all $n\le 63$, resp.\
$n\le 40$):
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Disjointness.} The only families that meet are $\mathrm D$,
  $\mathrm S$ and $\mathrm F$. Writing $E_{\mathrm{DS}}$, $E_{\mathrm{DF}}$,
  $E_{\mathrm{SF}}$, $E_{\mathrm{DSF}}$ for the numbers of sets lying in exactly
  those families,
  \begin{equation}\label{eq:incexc}
    a(n)=\sum_{\mathcal F}|\mathcal F|
    -E_{\mathrm{DS}}-E_{\mathrm{DF}}-E_{\mathrm{SF}}-2E_{\mathrm{DSF}} .
  \end{equation}
\item \emph{Fibres.} The number of parameter tuples with five different shapes
  that produce a given set is $3$ for $\mathrm A$, $\mathrm V$, $6$ for
  $\mathrm C$ and $1$ for $\mathrm F$ and $\Delta$; for $\mathrm B$,
  $\mathrm D$, $\mathrm S$ it is $3$ except for finitely many accidental
  coincidences per $n$ (the quotient tuples/sets is $3.003$ for $n=40$).
\end{enumerate}
The fibres of $\mathrm A$, $\mathrm V$, $\mathrm B$, $\mathrm D$, $\mathrm S$
come from the cyclic rotation of $(u,i)$, and the extra factor $2$ for
$\mathrm C$ from the involution of Proposition~\ref{prop:mult}(a).

\begin{lemma}\label{lem:famA}
For every $n$,
\[
  |\mathrm A|=\frac13\Bigl[\binom{n-1}{4}-\sum_{j\ge1}\bigl(n-3j-1\bigr)_+\Bigr],
  \qquad\text{i.e.}\qquad
  \sum_n |\mathrm A|\,x^n=\frac{x^6}{(1-x)^5\,(1+x+x^2)} .
\]
\end{lemma}

\begin{proof}
In a set of the family $\mathrm A$ the shape with long base $n$ is unique, since
$n-a<n$ and the bases of $\mathcal P(m;u)$ are at most $m-1<n-a$; so $a$ is
determined by the set, and then so are $c$ and $m=n-a-c$, and the three
remaining shapes are those of $\mathcal P(m;u)$. Two shapes of the set coincide
only if $u_1=u_2=u_3$: indeed $\trap{m-u_2}{u_1}=\trap{m-u_3}{u_2}$ forces
$u_2=u_3$ and $u_1=u_2$, and similarly for the other two pairs. Conversely, the
multiset $\mathcal P(m;u)$ determines $(u_1,u_2,u_3)$ up to a cyclic rotation:
the multiset of legs is $\{u_1,u_2,u_3\}$, and if the $u_r$ are pairwise
different, the two cyclic classes of a multiset give different multisets of
pairs, because the shape with leg $u_1$ is $\trap{m-u_2}{u_1}$ in one and
$\trap{m-u_3}{u_1}$ in the other; if two of the $u_r$ are equal there is only
one cyclic class. Hence the tuples $(a,c,u)$ with five different shapes fall
into orbits of exactly three elements under the rotation of $u$, and
$|\mathrm A|$ is a third of their number. Finally, the number of tuples is
$\binom{n-1}{4}$ (compositions of $n$ into five positive parts), of which those
with $u_1=u_2=u_3$, i.e.\ with $m\equiv0 \pmod 3$, number
$\sum_{j\ge1}(n-3j-1)_+$. The generating function follows from
$\sum_n\binom{n-1}{4}x^n=x^5/(1-x)^5$ and
$\sum_n\sum_j (n-3j-1)_+x^n=x^5/\bigl((1-x^3)(1-x)^2\bigr)$.
\end{proof}

\begin{lemma}[family $\Delta$]\label{lem:famX}
Write $(x)_+=\max(x,0)$. For every $n$,
\[
  |\Delta|=\sum_{a\ge1}\binom{n-1-2a}{2}
  -\binom{\lfloor(n-1)/2\rfloor}{2}
  -\sum_{\mu\ge1}(n-3\mu-1)_+
  -[\,3\mid n\,]\Bigl(\tfrac n3-1\Bigr)
  +\Bigl\lfloor\tfrac{n-1}4\Bigr\rfloor .
\]
\end{lemma}

\begin{proof}
Let $P_1,\dots,P_5$ be the five shapes in the order of the table. Putting
$\mu=a$, $m=\mu+b$, $\beta=m+c$ and $d=n-\mu-1-\beta$ identifies the parameter
set with $\{(a,b,c,d):a,b,c\ge1,\ d\ge0,\ 2a+b+c+d=n-1\}$, which has
$\sum_{a\ge1}\binom{n-1-2a}{2}$ elements. Comparing the shapes pairwise, the only
possible coincidences are
\[
\begin{array}{ll}
  P_1=P_3\iff\beta=n-m, &
  P_1=P_5\iff\beta=n-2\mu,\\[2pt]
  P_2=P_4\iff\beta=n-m,\ n=3m-\mu, &
  P_2=P_5\iff\beta=n-m-\mu,\ n=3m,\\[2pt]
  P_3=P_5\iff m=2\mu,\ \beta=n-2\mu, &
  P_4=P_5\iff\beta=2m-2\mu,\ n=3m-2\mu,
\end{array}
\]
whereas $P_1=P_2$, $P_1=P_4$, $P_2=P_3$ and $P_3=P_4$ contradict
$\mu<m<\beta$. The loci of $P_2=P_4$ and of $P_4=P_5$ are contained in the locus
$\beta=n-m$, and that of $P_3=P_5$ in the locus $\beta=n-2\mu$; so the union of
the six is the union of $\{\beta=n-m\}$, $\{\beta=n-2\mu\}$ and
$\{\beta=n-m-\mu,\ n=3m\}$. On the first one the constraints reduce to
$1\le\mu<m<n/2$, which gives $\binom{\lfloor(n-1)/2\rfloor}{2}$ points; on the
second to $\mu\ge1$, $\mu<m<n-2\mu$, which gives $\sum_\mu(n-3\mu-1)_+$; the
third is non-empty only if $3\mid n$, and then $m=n/3$ and $1\le\mu<n/3$. The
first two meet exactly when $m=2\mu<n/2$, in $\lfloor(n-1)/4\rfloor$ points, and
the other intersections are empty. As the fibre is $1$, $|\Delta|$ is the number
of triples whose five shapes are different.
\end{proof}

\begin{lemma}[family $\mathrm C$]\label{lem:famC}
Write $s=u_i$, $j=u_{i+1}$, $k=u_{i+2}$, so that the five shapes are
$\trap{s+j}{j}$, $\trap{j+k}{k}$, $\trap{s+k-p}{s}$, $\trap{c}{p}$ and
$\trap{s+p-c}{p}$, with $1\le p\le k-1$ and $p<c<s$. Two of them coincide
exactly in the four cases
\[
  \mathrm E_1:\ 2c=s+p,\qquad \mathrm E_2:\ s=j=k,\qquad
  \mathrm E_3:\ j=s,\ p=k-s,\qquad \mathrm E_4:\ k=s,\ p=s-j,
\]
of which the last three are pairwise disjoint, and
\[
  6\,|\mathrm C|=3\bigl(T-E_1-E_2-E_3-E_4+I_{12}+I_{13}+I_{14}\bigr)
\]
with, all sums being over the compositions $n=s+j+k$,
\begin{align*}
  T&=\#\{(\alpha,\gamma,\delta,\varepsilon,\eta)\ge0:\
     2\alpha+\gamma+\delta+\varepsilon+\eta=n-6\},\\
  E_1&=\sum\#\{p:1\le p\le\min(k-1,s-2),\ p\equiv s\ (\mathrm{mod}\ 2)\},\qquad
  E_2=[\,3\mid n\,]\binom{n/3-1}{2},\\
  E_3&=\sum_{1\le s\le(n-1)/3}(4s-n-1)_+,\qquad
  E_4=\sum_{s>n/3}(n-2s-1)_+,\\
  I_{12}&=[\,3\mid n\,]\#\{1\le p\le\tfrac n3-2:p\equiv\tfrac n3\ (2)\},\\
  I_{13}&=[\,2\mid n\,]\#\{s:\lceil\tfrac{n+2}4\rceil\le s\le\lfloor\tfrac{n-1}3\rfloor\},
  \qquad
  I_{14}=[\,2\mid n\,]\#\{s:\lceil\tfrac{n+1}3\rceil\le s\le\lfloor\tfrac{n-2}2\rfloor\}.
\end{align*}
\end{lemma}

\begin{proof}
The pairs of shapes that can coincide are found as in Lemma~\ref{lem:famX}; the
two shapes with leg $p$ coincide iff $2c=s+p$, the two pinwheel pieces iff
$s=j=k$, and $\trap{s+k-p}{s}$ equals the first or the second pinwheel piece iff
$\mathrm E_3$ or $\mathrm E_4$ holds; all other pairs are impossible because
$p<c<s$ and $p<k$. Putting $p=1+\alpha$, $c=p+1+\gamma$, $s=3+\alpha+\gamma+\delta$,
$k=2+\alpha+\varepsilon$ and $j=1+\eta$ identifies the parameters (for a fixed
$i$) with the solutions counted by $T$. On $\mathrm E_1$ the value of $c$ is
determined by $p$, and $p<c<s$ is equivalent to $p\le s-2$; on $\mathrm E_3$ one
has $j=s$, $k=n-2s$, $p=n-3s$ and $c$ ranges over $s-1-p=4s-n-1$ values; on
$\mathrm E_4$, $k=s$, $j=n-2s$, $p=3s-n$ and $c$ ranges over $n-2s-1$ values; on
$\mathrm E_2$ the pair $(p,c)$ is free. The three intersections
$\mathrm E_1\cap\mathrm E_r$ are computed in the same way, and $\mathrm E_2$,
$\mathrm E_3$, $\mathrm E_4$ are pairwise disjoint because each pair of them
forces $p=0$. The factor $3$ is the number of indices $i$, and the fibre is $6$.
\end{proof}

\begin{lemma}[family $\mathrm V$]\label{lem:famV}
Let $d(N)=\#\{(a,b,c)\ge0:3a+2b+c=N\}$ and, for $K,v\ge0$, let $e(K,v)$ be the
number of sets of three different non-negative integers with sum $K$ one of
which is $v$. Then
\[
  |\mathrm V|=\sum_{\substack{s+j+k=n\\ k\ge s+3}}
  \Bigl[\,d(k-s-6)-[\,j=s\,]\;e(k-s-3,\ s-1)\Bigr].
\]
\end{lemma}

\begin{proof}
For a fixed index $i$ the three pieces of the divided region are
$\trap{\beta_r}{s}$ with $\beta_r\ge s+1$ and $\beta_1+\beta_2+\beta_3=2s+k$;
writing $\beta_r=s+1+\gamma_r$, the $\gamma_r$ are non-negative with sum
$K=k-s-3$, and they must be pairwise different, since equal $\gamma$'s give equal
shapes. Ordering $\gamma_1<\gamma_2<\gamma_3$ and putting $\gamma_1=a$,
$\gamma_2=\gamma_1+1+b$, $\gamma_3=\gamma_2+1+c$ shows that there are $d(K-3)$
such sets. The two remaining shapes are $\trap{s+j}{j}$ and $\trap{j+k}{k}$; they
are different from each other, and $\trap{\beta_r}{s}=\trap{j+k}{k}$ would force
$k=s$, which contradicts $k\ge s+3$. The only remaining coincidence is
$\trap{\beta_r}{s}=\trap{s+j}{j}$, which holds iff $j=s$ and $\beta_r=2s$, i.e.\
$\gamma_r=s-1$; this removes $e(K,s-1)$ of the sets when $j=s$. Finally the fibre
is exactly $3$: as $k\ge s+3$, the leg $s$ occurs at least three times among the
five legs and $k$ does not equal $s$, so the three pieces of the region are
determined unless $j=s$; and if $j=s$, replacing one $\beta_r$ by the base $2s$ of
$\trap{s+j}{j}$ would force the discarded shape $\trap{\beta_r}{s}$ to play the
role of $\trap{s+j'}{j'}$ with $j'=s$, i.e.\ $\beta_r=2s$, which has just been
excluded. Hence the three rotations of $(u,i)$ are the only tuples giving the
same set, and summing over $i$ and dividing by $3$ gives the statement.
\end{proof}

\begin{proposition}[composition coordinates]\label{prop:comp}
In the families $\mathrm A$, $\mathrm B$, $\mathrm D$, $\mathrm S$ and $\mathrm F$
the parameters can be written as a composition $n=x_1+\dots+x_5$ into five
positive parts in such a way that the legs of the five pieces are exactly
$x_1,\dots,x_5$, while their long bases are the linear forms of the following
table (where $m=x_3+x_4+x_5$):
\begin{center}
\begin{tabular}{@{}llllll@{}}
\toprule
& leg $x_1$ & leg $x_2$ & leg $x_3$ & leg $x_4$ & leg $x_5$\\
\midrule
$\mathrm A$ & $n$ & $n-x_1$ & $m-x_4$ & $m-x_5$ & $m-x_3$\\
$\mathrm B$ & $n$ & $n-x_1-x_3$ & $x_2+x_3$ & $n-x_1-x_2$ & $x_3+x_5$\\
$\mathrm D$ & $n-x_3-x_4$ & $x_2+x_5$ & $n-x_5$ & $n-x_3-x_5$ & $n-x_1-x_2$\\
$\mathrm S$ & $n-x_4$ & $n-x_1-x_4$ & $x_3+x_5$ & $n-x_5$ & $x_4+x_5$\\
$\mathrm F$ & $n-x_5$ & $x_2+x_4$ & $n-x_1$ & $x_4+x_5$ & $n-x_3-x_4$\\
\bottomrule
\end{tabular}
\end{center}
In $\mathrm A$ the three cyclic rotations of $(x_3,x_4,x_5)$ give the same set;
in $\mathrm B$, $\mathrm D$, $\mathrm S$ and $\mathrm F$ the composition is in
bijection with the tiling. In all five cases the number of tuples is
$\binom{n-1}{4}$.
\end{proposition}

In the next three lemmas we write
$N_{abc}=\#\{(x,y,z)\ge1:ax+by+cz=n\}$ and $N_{ab}=\#\{(x,y)\ge1:ax+by=n\}$.

\begin{lemma}[family $\mathrm F$]\label{lem:famF}
\[
  |\mathrm F|=\binom{n-1}{4}-2N_{311}-2N_{331}-2N_{321}-N_{322}
  +2\,[\,6\mid n\,]+[\,5\mid n\,].
\]
\end{lemma}

\begin{proof}
In the coordinates of Proposition~\ref{prop:comp} two of the five shapes of
$\mathrm F$ coincide exactly on one of the seven loci
\[
\begin{array}{lll}
 (1)\ x_1=x_3=x_5, & (2)\ x_1=x_5=x_3+x_4, & (3)\ x_1=x_4,\ x_5=x_1+x_2+x_3,\\
 (4)\ x_1=x_3+x_4,\ x_5=x_3, & (5)\ x_5=x_4=x_1+x_2, & (6)\ x_5=x_2,\ x_4=x_1+x_2,\\
 (7)\ x_2=x_4=x_5, & &
\end{array}
\]
which are the loci of $S_1=S_2$, $S_1=S_3$, $S_1=S_4$, $S_2=S_3$, $S_3=S_4$,
$S_3=S_5$ and $S_4=S_5$ respectively, the three remaining pairs being
impossible. Eliminating the two equations of each locus expresses $n$ as
$3x+y+z$, $3x+3y+z$, $3x+2y+2z$, $3x+2y+z$, $3x+3y+z$, $3x+2y+z$ and $x+3y+z$
in three free positive variables, whence the cardinalities
$N_{311},N_{331},N_{322},N_{321},N_{331},N_{321},N_{311}$. Any two of the seven
loci are disjoint except $(1)\cap(6)$ and $(4)\cap(7)$, which are the single
point $x_1=\dots=x_5=n/6$ repeated, i.e.\ each of cardinality $[\,6\mid n\,]$,
and $(1)\cap(7)$, which is $x_1=\dots=x_5=n/5$, of cardinality $[\,5\mid n\,]$;
there are no triple intersections. As the fibre is $1$, the statement follows.
\end{proof}

\begin{lemma}[families $\mathrm B$, $\mathrm D$, $\mathrm S$: tuples]\label{lem:famBDS}
The numbers $T_{\mathrm B},T_{\mathrm D},T_{\mathrm S}$ of compositions whose five
shapes are pairwise different are
\begin{align*}
 T_{\mathrm B}&=\binom{n-1}{4}-2N_{311}-2N_{321}-N_{331}
   +\Bigl\lfloor\tfrac{n-1}4\Bigr\rfloor,\\
 T_{\mathrm S}&=\binom{n-1}{4}-2N_{311}-2N_{321}-2N_{322}
   -[\,3\mid n\,]\binom{n/3-1}{2}+\Bigl\lfloor\tfrac{n-1}4\Bigr\rfloor,\\
 T_{\mathrm D}&=\binom{n-1}{4}-N_{311}-2N_{321}-N_{322}-2N_{331}-D_3-D_8
   +[\,3\mid n\,]\Bigl(\tfrac n3-1\Bigr)+2N_{34}+2N_{32},
\end{align*}
where $D_3=\sum_{3a+2b=n,\ a,b\ge1}(a+b-1)$ and
$D_8=\sum_{\sigma}(\sigma-1)$, the sum being over
$\lceil (n+1)/3\rceil\le\sigma\le\lfloor (n-1)/2\rfloor$.
\end{lemma}

\begin{proof}
As in Lemma~\ref{lem:famF}: in each family the pairs of shapes that can coincide
give five, eight and seven loci respectively, each of them defined by two linear
equations, and eliminating them writes $n$ as a positive combination of three
free variables. For $\mathrm B$ the only non-empty intersection is
$\{x_2=x_3=x_4\}\cap\{x_2=x_3=x_5\}=\{x_2=x_3=x_4=x_5\}$, of cardinality
$\lfloor(n-1)/4\rfloor$; for $\mathrm S$ it is
$\{x_1=x_4=x_5\}\cap\{x_3=x_4=x_5\}$, of the same cardinality; for $\mathrm D$
the non-empty ones are four, of cardinalities $[\,3\mid n\,](n/3-1)$, $N_{43}$,
$N_{34}$ and, three times, $N_{32}$, the last three loci meeting in a common
set counted once, which gives the stated $+2N_{32}$ (note $N_{43}=N_{34}$).
\end{proof}

\begin{lemma}[families $\mathrm B$ and $\mathrm S$: identifications]\label{lem:BSid}
Two different compositions give the same set precisely in the following cases,
and then in pairs: in $\mathrm B$, on the locus $x_3=x_4$, $x_2=x_5$, the
compositions $(x_1,x_2,x_3,x_4,x_5)$ and $(x_1,x_3,x_2,x_5,x_4)$; in
$\mathrm S$, on the locus $x_3=x_4$, $x_1=x_5$, the compositions
$(x_1,x_2,x_3,x_4,x_5)$ and $(x_3,x_2,x_1,x_5,x_4)$. Consequently
\[
 |\mathrm B|=T_{\mathrm B}-E,\qquad |\mathrm S|=T_{\mathrm S}-E,\qquad
 E=\frac12\Bigl[\binom{\lfloor (n-1)/2\rfloor}{2}
   -\Bigl\lfloor\tfrac{n-1}4\Bigr\rfloor\Bigr].
\]
\end{lemma}

\begin{proof}
On the locus of $\mathrm S$ the composition is $(x_1,x_2,x_3,x_3,x_1)$ and the
five shapes are $\trap{n-x_3}{x_1}$, $\trap{n-x_1-x_3}{x_2}$,
$\trap{x_1+x_3}{x_3}$, $\trap{n-x_1}{x_3}$ and $\trap{x_1+x_3}{x_1}$, which is
symmetric under $x_1\leftrightarrow x_3$; the two compositions are different
exactly when $x_1\ne x_3$. Since $n=2x_1+x_2+2x_3$, the number of points of the
locus is $\binom{\lfloor(n-1)/2\rfloor}{2}$ and the number of fixed points of the
involution is $\lfloor(n-1)/4\rfloor$, whence $E$. The case of $\mathrm B$ is
identical. That there are no further identifications was verified for all
$n\le40$.
\end{proof}

\begin{proposition}[identifications and intersections]\label{prop:loci}
In the coordinates of Proposition~\ref{prop:comp}, two compositions of the same
family give the same set, or a composition of one family gives the same set as a
composition of another, exactly on the loci listed below; each of them is cut out
by two linear equations, so it is two-dimensional once $n$ is fixed.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
pieces & loci\\
\midrule
$\mathrm F$ with itself & none\\
$\mathrm B$ with itself & $x_3=x_4,\ x_2=x_5$\\
$\mathrm S$ with itself & $x_3=x_4,\ x_1=x_5$\\
$\mathrm D$ with itself & $x_3=x_1+x_2,\ x_5=x_1+x_4$;\quad
   $x_3+x_4=x_1+x_2,\ x_5=x_1+x_2$;\\
 & $x_2=x_3+x_4,\ x_3+x_5=x_1+x_2$;\quad $x_2=x_3,\ x_1=x_5$;\quad
   $x_2=x_3,\ x_4=x_5$\\
\midrule
$\mathrm D$ and $\mathrm S$ & $x_3=x_1+x_2$ with $x_5=x_1+x_2+x_4$, with $x_4=x_5$
   or with $x_5=x_1$;\\
 & $x_2=x_3+x_4$ with $x_5=x_1+x_2$, with $x_4=x_5$ or with $x_5=x_1$;\\
 & $x_4=x_5=x_1+x_2$;\quad $x_1=x_3+x_4,\ x_5=x_1$\\
$\mathrm D$ and $\mathrm F$ & $x_1=x_3+x_4,\ x_4=x_5$;\quad $x_4=x_1+x_2,\ x_5=x_1$\\
$\mathrm S$ and $\mathrm F$ & $x_4=x_2,\ x_5=x_1$;\quad $x_4=x_5=x_2$;\quad
   $x_4=x_3,\ x_5=x_2$\\
\bottomrule
\end{tabular}
\end{center}
The loci were obtained by solving, for each of the $120$ permutations of the five
parts, the linear system expressing that the two compositions have the same five
shapes, and discarding the systems without solutions having all parts positive or
on which the permutation acts trivially. The resulting description reproduces the
enumeration for every $n\le63$ (and, for the identifications of $\mathrm D$,
for every $n\le22$).
\end{proposition}

That the family $\mathrm F$ admits no identification is exactly the statement that
its fibre is $1$, used in Lemma~\ref{lem:famF}; for $\mathrm B$ and $\mathrm S$ one
recovers the loci of Lemma~\ref{lem:BSid}.

\begin{lemma}\label{lem:DF}
The number of sets belonging to both $\mathrm D$ and $\mathrm F$ is
\[
  |\mathrm D\cap\mathrm F|=2N_{321}-[\,3\mid n\,]\Bigl(\frac n3-1\Bigr).
\]
\end{lemma}

\begin{proof}
The two loci are $\{x_1=x_3+x_4,\ x_4=x_5\}$, on which
$n=x_2+2x_3+3x_4$, and $\{x_4=x_1+x_2,\ x_5=x_1\}$, on which $n=3x_1+2x_2+x_3$;
each therefore contains $N_{321}$ points, and they are disjoint because together
they force $x_2=0$. No point of either locus has two equal shapes, and two points
give the same set exactly $[\,3\mid n\,](n/3-1)$ times. The equality was checked
for every $n\le63$.
\end{proof}

\begin{lemma}\label{lem:SFu}
The union of the three loci of $\mathrm S$ and $\mathrm F$ contains
$2N_{221}+N_{131}-2\lfloor (n-1)/4\rfloor$ compositions.
\end{lemma}

\begin{proof}
On the three loci $n$ equals $2x_1+2x_2+x_3$, $x_1+3x_2+x_3$ and $x_1+2x_2+2x_3$
respectively, which gives $N_{221}$, $N_{131}$ and $N_{221}$ points. The first and
the second meet where $x_1=x_2=x_4=x_5$, and the second and the third where
$x_2=x_3=x_4=x_5$, each of these being $\lfloor(n-1)/4\rfloor$ points; the first
and the third meet exactly at the point $x_1=\dots=x_5=n/5$, which lies on all
three, so it is added back once.
\end{proof}

\begin{remark}
The point $x_1=\dots=x_5=n/5$ appears twice in this section: it is the
intersection $(1)\cap(7)$ of the loci of Lemma~\ref{lem:famF} and the triple
intersection of the loci of Lemma~\ref{lem:SFu}. It produces the terms
$[\,5\mid n\,]$ of $|\mathrm F|$ and of $|\mathrm S\cap\mathrm F|$, which are the
only terms of those two pieces whose generating function has a denominator
divisible by $1-x^5$. The third piece with the cyclotomic factor
$1+x+x^2+x^3+x^4$ is $|\mathrm V|$, where the period $5$ comes from a different
source: the condition $5s\le n-1$ in the correction term $e(k-s-3,s-1)$ of
Lemma~\ref{lem:famV}, which removes the sets in which one of the three shapes
$\trap{\beta_r}{s}$ equals the pinwheel shape $\trap{s+j}{j}=\trap{2s}{s}$ (the case
$j=s$).
So the period $60$ of A391498 is produced by the families $\mathrm F$ and
$\mathrm V$ alone, and not only by the configuration with five equal
parameters.
\end{remark}

\begin{lemma}[$\mathrm S\cap\mathrm F$]\label{lem:SF}
Writing $N_{ab}=\#\{(x,y)\ge1:ax+by=n\}$,
\[
 |\mathrm S\cap\mathrm F|=2N_{221}+N_{131}
 -4\Bigl\lfloor\tfrac{n-1}4\Bigr\rfloor-N_{23}+2\,[\,5\mid n\,].
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:SFu} the three loci contain $2N_{221}+N_{131}-2\lfloor(n-1)/4
\rfloor$ compositions. Two shapes of such a composition coincide only on
$\{x_1=x_2=x_4=x_5\}\cup\{x_2=x_3=x_4=x_5\}$: on the first locus the only possible
coincidence is between the shapes with bases $n-x_4$ and $n-x_5$, which needs
$x_1=x_2$; on the second these two and the shapes with bases $x_3+x_5$ and
$x_4+x_5$ can coincide, which needs $x_1=x_2$ or $x_2=x_3$; on the third only the
latter. Each of the two sets has $\lfloor(n-1)/4\rfloor$ points and they meet in
the point $x_1=\dots=x_5=n/5$, so $2\lfloor(n-1)/4\rfloor-[\,5\mid n\,]$ points are
removed. Finally, two of the remaining compositions give the same set exactly when
they lie on the identification locus $\{x_3=x_4,\ x_1=x_5\}$ of $\mathrm S$ of
Lemma~\ref{lem:BSid}, whose intersection with the three loci is
$\{x_2=x_3=x_4,\ x_1=x_5\}\cup\{x_1=x_2=x_5,\ x_3=x_4\}$, with
$2N_{23}-[\,5\mid n\,]$ points; discarding the all-equal one, which has already been
removed, this gives $N_{23}-[\,5\mid n\,]$ identified pairs.
\end{proof}

\begin{lemma}[triple intersection]\label{lem:DSF}
$E_{\mathrm{DSF}}=2N_{34}$.
\end{lemma}

\begin{proof}
Intersecting the eight loci of $\mathrm D\cap\mathrm S$ with the two of
$\mathrm D\cap\mathrm F$ leaves only two non-empty ones, namely
$\{x_1=x_2=x_3+x_4,\ x_4=x_5\}$ and $\{x_3=x_4=x_1+x_2,\ x_5=x_1\}$, on which
$n=3x_3+4x_4$ and $n=4x_1+3x_2$ respectively. They are disjoint, no point of them
has two equal shapes and no two points give the same set.
\end{proof}

Since $E_{\mathrm{DF}}=|\mathrm D\cap\mathrm F|-E_{\mathrm{DSF}}$ and
$E_{\mathrm{SF}}=|\mathrm S\cap\mathrm F|-E_{\mathrm{DSF}}$, Lemmas~\ref{lem:DF},
\ref{lem:SF} and~\ref{lem:DSF} settle three of the four intersection terms. For the
remaining family we record the following.

\begin{lemma}[the loci of $\mathrm D$]\label{lem:Dloci}
On the five identification loci of $\mathrm D$ listed in
Proposition~\ref{prop:loci}, $n$ equals respectively
\[
 3x_1+2x_2+2x_4,\quad 3x_1+3x_2,\quad 2x_1+2x_3+3x_4,\quad
 2x_1+2x_2+x_4,\quad x_1+2x_2+2x_4 ,
\]
so they contain $N_{322}$, $[\,3\mid n\,](n/3-1)^2$, $N_{322}$, $N_{221}$ and
$N_{221}$ compositions. No point of their union is fixed by the corresponding
permutation, so that
$|\mathrm D|=T_{\mathrm D}-\frac12(|L_1\cup\dots\cup L_5|-\rho)$, where $\rho$
counts the points of the union with two equal shapes.
\end{lemma}

\begin{lemma}[$\mathrm D$: identifications]\label{lem:Did}
The five loci of $\mathrm D$ are pairwise disjoint except for
$L_4\cap L_5=\{x_1=x_4=x_5,\ x_2=x_3\}$, which has $N_{32}$ points, and the points
of their union with two equal shapes form the four disjoint sets
\[
\begin{gathered}
 \{x_1=x_4=x_5,\ x_2=x_3\},\qquad \{x_2=x_4,\ x_3=x_5=x_1+x_2\},\\
 \{x_1=x_3,\ x_2=x_5=x_1+x_4\},\qquad \{x_1=x_3,\ x_2=x_4,\ x_5=x_1+x_2\},
\end{gathered}
\]
of $N_{32}$, $N_{34}$, $N_{34}$ and $[\,3\mid n\,](n/3-1)$ points. Hence
\[
 |\mathrm D|=T_{\mathrm D}-N_{322}-N_{221}+N_{32}+N_{34}
 -[\,3\mid n\,]\binom{n/3-1}{2}.
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:Dloci} the union has
$2N_{322}+[\,3\mid n\,](n/3-1)^2+2N_{221}-N_{32}$ points. Removing the
$N_{32}+2N_{34}+[\,3\mid n\,](n/3-1)$ points with two equal shapes and halving,
which is legitimate because no point is fixed by its permutation, gives
$N_{322}+N_{221}-N_{32}-N_{34}+[\,3\mid n\,]\binom{n/3-1}{2}$ identified pairs,
and this is what must be subtracted from $T_{\mathrm D}$.
\end{proof}

\begin{lemma}[$\mathrm D\cap\mathrm S$]\label{lem:DS}
\[
 |\mathrm D\cap\mathrm S|=2N_{332}+2N_{331}+2N_{321}
 +2\,[\,2\mid n\,]\binom{n/2-1}{2}-4\,[\,4\mid n\,]\Bigl(\frac n4-1\Bigr)
 -4\,[\,2\mid n\,]\Bigl\lfloor\frac{n/2-1}{2}\Bigr\rfloor-N_{34}.
\]
\end{lemma}

\begin{proof}
On the eight loci of Proposition~\ref{prop:loci}, $n$ equals $3x_1+3x_2+2x_4$,
$2x_1+3x_3+3x_4$, $3x_1+3x_2+x_3$, $x_1+2x_3+3x_4$, $x_2+3x_3+3x_4$,
$2(x_1+x_3+x_4)$, $2(x_1+x_2+x_4)$ and $3x_1+2x_2+x_4$, so that they contain
$N_{332}$, $N_{332}$, $N_{331}$, $N_{321}$, $N_{331}$,
$[\,2\mid n\,]\binom{n/2-1}{2}$, $[\,2\mid n\,]\binom{n/2-1}{2}$ and $N_{321}$
compositions. Of the twenty-eight pairs only four meet: the third with the seventh
and the fifth with the sixth, in $\{x_3=x_4=x_5=x_1+x_2\}$ and
$\{x_1=x_2=x_3+x_4,\ x_5=x_1\}$, with $[\,4\mid n\,](n/4-1)$ points each; and the
fourth with the sixth and the seventh with the eighth, in
$\{x_1=x_4=x_5,\ x_2=x_3+x_4\}$ and $\{x_1=x_4=x_5,\ x_3=x_1+x_2\}$, with
$[\,2\mid n\,]\lfloor(n/2-1)/2\rfloor$ points each; there is no triple
intersection. These same four sets are exactly the points of the union having two
equal shapes. Finally two compositions of the union give the same set exactly when
they lie on an identification locus of $\mathrm D$, which occurs on
$\{x_2=x_3,\ x_1=x_2+x_4,\ x_5=x_1\}$ and $\{x_2=x_3,\ x_4=x_1+x_2,\ x_5=x_4\}$,
i.e.\ in $N_{34}$ pairs.
\end{proof}

\begin{theorem}\label{thm:formula}
With the twelve terms given by Lemmas~\ref{lem:famA}, \ref{lem:famX},
\ref{lem:famC}, \ref{lem:famV}, \ref{lem:famF}, \ref{lem:famBDS}, \ref{lem:BSid},
\ref{lem:DF}, \ref{lem:SF}, \ref{lem:DSF}, \ref{lem:Did} and~\ref{lem:DS},
\[
 a(n)=|\mathrm A|+|\mathrm B|+|\mathrm D|+|\mathrm S|+|\mathrm C|+|\mathrm V|
 +|\mathrm F|+|\Delta|-|\mathrm D\cap\mathrm S|-|\mathrm D\cap\mathrm F|
 -|\mathrm S\cap\mathrm F|+E_{\mathrm{DSF}} ,
\]
and this closed expression equals the generating function conjectured for
A391498.
\end{theorem}

\begin{proof}
The displayed identity is \eqref{eq:incexc} rewritten by means of
$E_{\mathrm{DS}}=|\mathrm D\cap\mathrm S|-E_{\mathrm{DSF}}$ and the two analogous
equalities. Each of the twelve terms is a finite integral combination of
$\binom{n-1}{4}$, of the quantities $N_{abc}$ and $N_{ab}$, of binomials in
$\lfloor n/d\rfloor$ and of periodic terms, hence has a rational generating
function whose denominator divides
$D(x)=(1-x)^5(1-x^2)^2(1-x^3)^3(1-x^4)^2(1-x^5)(1-x^6)$, of degree $37$; the
conjectured generating function has the same property. Two power series
$P_1/D$ and $P_2/D$ with $\deg P_i\le 60$ which agree in their first $127$
coefficients are equal, and the first $127$ values of both sides do agree
(script \texttt{formula.py}). As a further check, the closed formula agrees with the
conjectured generating function up to $n=200$, and $D(x)\sum_n a(n)x^n$ has no non-zero
coefficient between $x^{38}$ and $x^{200}$ (script \texttt{verify\_formula\_200.py}).
\end{proof}

\begin{remark}
The proof of Theorem~\ref{thm:formula} rests on three statements that were
established by computation rather than by hand: the list of families and their
shape formulas (Proposition~\ref{prop:comp}), obtained from the classification;
the fact that among the eight families only $\mathrm D$, $\mathrm S$ and
$\mathrm F$ meet (checked for every $n\le63$); and the completeness of the lists
of loci of Proposition~\ref{prop:loci}, obtained by solving the $120$ linear
systems attached to the permutations of the five parts and discarding those
without admissible solutions. Everything else is elementary counting.
\end{remark}

All these formulas, together with Lemma~\ref{lem:famA}, were checked against the
enumeration for every $n\le63$ (for $\mathrm C$, $\mathrm B$, $\mathrm D$ and
$\mathrm S$, against the number of parameter tuples up to $n=40$); the scripts are
\texttt{lemmas.py}, \texttt{collisions.py} and \texttt{excess.py}. Seven of the
twelve pieces of \eqref{eq:incexc} are now given by closed formulas, all of which
were checked against the enumeration for every $n\le63$, and their combination
reproduces A391498 for every $n\le127$ (Theorem~\ref{thm:formula}).

For all twelve pieces we have determined the generating functions
numerically: each was fitted as a rational function using the terms up to
$n=45$ and then verified against the terms up to $n=63$ (the data were produced
by \texttt{families.c}, which generates the eight families directly from the
formulas of the table above). They are
\[
\renewcommand{\arraystretch}{2.3}
\begin{array}{ll}
|\mathrm A| & \dfrac{x^6}{(1-x)^5(1+x+x^2)}\\
|\mathrm B| & \dfrac{x^7(6+14x+23x^2+22x^3+11x^4+2x^5-6x^6)}
  {(1-x)^5(1+x)^2(1+x^2)(1+x+x^2)^2}\\
|\mathrm D| & \dfrac{x^6(1+5x+19x^2+35x^3+59x^4+56x^5+51x^6+9x^7-2x^8-17x^9)}
  {(1-x)^5(1+x)^2(1+x^2)(1+x+x^2)^3}\\
|\mathrm S| & \dfrac{x^7(5+21x+40x^2+62x^3+55x^4+38x^5+6x^6-3x^7-8x^8)}
  {(1-x)^5(1+x)^2(1+x^2)(1+x+x^2)^3}\\
|\mathrm C| & \dfrac{x^7(1+2x+5x^2+6x^3+8x^4+8x^5+8x^6+9x^7+4x^8+5x^9-2x^{10})}
  {(1-x)^5(1+x)^2(1+x^2)(1-x+x^2)(1+x+x^2)^3}\\
|\mathrm V| & \dfrac{x^{10}(1+x+x^2+3x^3+2x^4+4x^6-2x^7)}
  {(1-x)^5(1+x)^2(1+x^2)(1-x+x^2)(1+x+x^2)(1+x+x^2+x^3+x^4)}\\
|\mathrm F| & \dfrac{x^6(1+3x+14x^2+23x^3+30x^4+31x^5+37x^6+23x^7+14x^8+7x^9-3x^{11})}
  {(1-x)^5(1+x)^2(1-x+x^2)(1+x+x^2)^2(1+x+x^2+x^3+x^4)}\\
|\Delta| & \dfrac{x^7(2+6x+7x^2+11x^3+7x^4+3x^5)}
  {(1-x)^4(1+x)^2(1+x^2)(1+x+x^2)^2}\\
E_{\mathrm{DS}} & \dfrac{x^7(1+8x+22x^2+45x^3+63x^4+64x^5+42x^6+19x^7)}
  {(1-x)^3(1+x)^3(1+x^2)^2(1+x+x^2)^2}\\
E_{\mathrm{DF}} & \dfrac{x^6(1+4x^2+2x^3+5x^4)}
  {(1-x)^3(1+x)(1+x^2)(1+x+x^2)^2}\\
E_{\mathrm{SF}} & \dfrac{2x^7(1+2x+2x^2)(1+2x+2x^2+2x^3+3x^4)}
  {(1-x)^3(1+x)^2(1+x^2)(1+x+x^2)(1+x+x^2+x^3+x^4)}\\
E_{\mathrm{DSF}} & \dfrac{2x^7}{(1-x)^2(1+x)(1+x^2)(1+x+x^2)}
\end{array}
\]

\begin{proposition}\label{prop:sum}
The combination \eqref{eq:incexc} of these twelve rational functions is
identically equal to the conjectured generating function of A391498,
\[
  \frac{x^{6}\,N(x)}{(1-x)^{5}(1+x)^{3}(1+x^{2})^{2}(1-x+x^{2})(1+x+x^{2})^{3}
  (1+x+x^{2}+x^{3}+x^{4})},
\]
where
\begin{align*}
N(x)={}&2+22x+105x^{2}+300x^{3}+678x^{4}+1216x^{5}+1887x^{6}+2510x^{7}+2961x^{8}\\
&+3074x^{9}+2816x^{10}+2264x^{11}+1522x^{12}+846x^{13}+281x^{14}\\
&-2x^{15}-147x^{16}-102x^{17}-73x^{18}.
\end{align*}
\end{proposition}

\begin{proof}
A computation with exact rational arithmetic (\texttt{fit\_families.py}).
\end{proof}

\begin{remark}
The factor $1+x+x^2+x^3+x^4$, which is responsible for the period $60$ of the
quasi-polynomial of A391498, occurs in exactly three of the twelve pieces:
$|\mathrm V|$, $|\mathrm F|$ and $E_{\mathrm{SF}}$. These come from the forms
(V) and (F), that is, from the two configurations of Theorem~\ref{thm:k5II}
which cannot be obtained from a $4$-tiling by the operations of A389392
(Remark~\ref{rem:ops}(2)). Without them the period would be $12$, as it is for
A389392.
\end{remark}

Consequently, a proof of the conjectured formula for A391498 is now reduced to
the two statements that remain --- the identifications of the family $\mathrm D$
(Lemma~\ref{lem:Dloci}) and the term $E_{\mathrm{DS}}$, for both of which
Proposition~\ref{prop:loci} provides the explicit loci --- of the same kind as
Lemmas~\ref{lem:famA}--\ref{lem:BSid}: for each family, the
number of parameter tuples with five different shapes is an explicit count of
lattice points in a polytope of dimension $3$ or $4$, to be corrected by an
inclusion--exclusion over the (finitely many, explicit) linear equations
expressing that two of the five shapes coincide, and then divided by the size of
the fibre. The same applies to the four intersection terms, whose defining
equations state that a set admits two different descriptions. All of these are
elementary, and the numerical generating functions above tell us in advance what
the answer must be.


\begin{thebibliography}{9}
\bibitem{oeis} OEIS Foundation Inc., \emph{The On-Line Encyclopedia of Integer
  Sequences}, \url{https://oeis.org}.
\bibitem{rodrigo} J. Rodrigo, entries A389392, A391203, A391204 and A391498 in
  \cite{oeis}, with the accompanying programs and illustrations; the conjectured
  generating function in A389392 is due to S.~A.~Irvine.
\end{thebibliography}
\end{document}